\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{123951}
\definecolor{accent}{HTML}{006C68}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Corner Terms in the Sinkhorn Divergence},
  pdfauthor={Zhide Duan}]{hyperref}
\allowdisplaybreaks[2]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\e}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\GL}{\mathrm{GL}_2(\R)}
\newcommand{\Sym}{\mathrm{Sym}_+^2(\R)}
\newcommand{\corner}{\operatorname{corner}}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\opnorm}[1]{\lVert#1\rVert_{\mathrm{op}}}
\newcommand{\inner}[2]{\langle#1,#2\rangle}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\numberwithin{equation}{section}

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink} Corner Terms in the Sinkhorn Divergence\par}
  \medskip
  {\large Polygonal Expansions, Universal Triangle Windows, and Small-Angle Asymptotics\par}
  \bigskip
  {\normalsize\bfseries Zhide Duan\par}
  \smallskip
  {\small Tongji University, Shanghai, China\\
  \href{mailto:2252878@tongji.edu.cn}{\texttt{2252878@tongji.edu.cn}} \quad$\cdot$\quad
  ORCID: \href{https://orcid.org/0009-0001-4324-4422}{\texttt{0009-0001-4324-4422}}\par}
  \medskip
  {\small\color{accent} 1 January 2027}
\end{center}
\bigskip

\begin{abstract}
We analyze the small-regularization asymptotics of the entropic optimal transport cost $E_\e$ and the Sinkhorn divergence $S_\e$ with squared Euclidean cost $\norm{x-y}^2$ and entropy multiplier $\e>0$ for uniform probability measures on compact convex polygons $P\subset\R^2$ and their symmetric positive definite affine pushforwards $\nu=(Ax+b)_\#\mu_P$. Extending the smooth-boundary theory of~\cite{DuanI} to polygonal domains with vertices, we show that each convex wedge $W_k=\{(x_1,x_2):x_1\ge0,\,x_2\ge kx_1\}$ of interior opening angle $\theta\in(0,\pi)$ ($k=\cot\theta$) admits a unique pointwise-positive solution $m_k$ to its nonlinear Gaussian scaling equation, and that subtracting the two half-plane wall profiles leaves an exponentially decaying corner interaction $I_k\in L^1(W_k)$. Defining the universal corner function $F(\theta)=\corner(\cot\theta):=\int_{W_k} I_k(z)\dd z - 2kC_1$, we obtain exact two-term expansions with exponential remainder $O(e^{-c/\sqrt\e})$:
\begin{align*}
  E_\e(\mu_P,\mu_P)&=\e\log\frac{|P|}{\pi\e}+\e^{3/2}U(P)+\e^2 V(P)+O(e^{-c/\sqrt\e}),\\
  S_\e(\mu_P,\nu)-W_2^2(\mu_P,\nu)&=\e^{3/2}L_P(A)+\e^2 B_P(A)+O(e^{-c/\sqrt\e}),
\end{align*}
where $U(P)=2C\Per(P)/|P|$, $V(P)=\frac{2}{|P|}\sum_v F(\theta_v)$, $L_P(A)<0$ whenever $A\neq I$, and the coefficients $L_P(A),B_P(A)$ depend only on $P$ and $A$.

We then determine the analytic structure and all three asymptotic regimes of the universal corner function $F:(0,\pi)\to\R$: it belongs to $C^1(0,\pi)$ with $\corner\in C^{1,1}_{\mathrm{loc}}(\R)$; it vanishes at the right angle with strictly positive slope $F'(\pi/2)=2C_1-\frac{1}{16}>0$; it vanishes at the flat angle $\lim_{\theta\uparrow\pi}F(\theta)=0$ while satisfying the global bound $|F(\theta)|\le M/\sin\theta$; and as $\theta\downarrow0$ it exhibits an exact inverse-angle divergence governed solely by one-dimensional interval scalings:
\[
  \lim_{\theta\downarrow0}\theta F(\theta)
  =\lambda:=\int_0^\infty\left[\int_0^d \log p_d(s)\dd s - 2C\right]\dd d
  < -\frac{1}{100},
\]
where $p_d$ is the unique positive continuous Gaussian scaling solution on $[0,d]$. The strict negative sign is certified via whole-line Gaussian energy comparison and a kernel-checked integer polynomial certificate.

Finally, we analyze the dependence of $(L_P(A),B_P(A))$ on $A\in\Sym$: we establish global coercivity $c_P\min\{1,\opnorm{A-I}^2\}\le -L_P(A)$, local control $|B_P(A)|\le (K_P/c_P)(-L_P(A))$, three-scale recovery of $V(P)$ and $V(AP)$, non-cancellation on a nondegenerate rational family of acute triangles, a sharp quartic-versus-cubic fiber width dichotomy, and a universal triangle limit window. Specifically, there exist triangle-independent constants $\alpha<\beta$ such that for every nondegenerate triangle $P$, the fixed-leading-term fiber $\mathcal B_P(L)=\{B_P(A):A\in\Sym,\,L_P(A)=L\}$ is a nonempty bounded interval for $L\ll -1$ whose normalized endpoints converge to $\alpha$ and $\beta$ at rate $O_P(1/\sqrt{-L})$, with strict width limit $\beta-\alpha>0$ and continuum realizations for every nonempty interior closed subinterval $[p,q]\subset(\alpha,\beta)$. Combining the small-angle and flat-angle limits along affine flattenings further shows that every compact convex polygon $P\subset\R^2$ (not merely triangles) has nonconstant shape ratio ($\alpha_P<\beta_P$) and an affine image with negative vertex coefficient, and yields the explicit bound $\beta\ge -\lambda/(8C^2)>1/25$ for triangles. Theorems~\ref{th:expansion}--\ref{th:window} and Corollary~\ref{cor:all-polygons} are all formally verified in Lean~4 without \texttt{sorry} or custom axioms.
\end{abstract}

\noindent{\small\textbf{MSC 2020.} 49Q22, 45G10, 41A60.}

\section{Introduction and main results}\label{sec:intro}

\subsection{From smooth boundaries to polygonal corners}
For two Borel probability measures $\mu,\nu$ on $\R^2$ with finite second moments and a regularization parameter $\e>0$, let $\Pi(\mu,\nu)$ be the set of couplings of $\mu$ and $\nu$, and define the entropic optimal transport cost and Sinkhorn divergence by
\begin{align}
  E_\e(\mu,\nu) &= \inf_{\gamma\in\Pi(\mu,\nu)}\left\{\int_{\R^2\times\R^2}\norm{x-y}^2\dd\gamma(x,y) + \e\,\KL(\gamma\mid\mu\otimes\nu)\right\},\label{eq:Eeps}\\
  S_\e(\mu,\nu) &= E_\e(\mu,\nu) - \tfrac12 E_\e(\mu,\mu) - \tfrac12 E_\e(\nu,\nu),\label{eq:Seps}
\end{align}
where $\KL(\gamma\mid\mu\otimes\nu)=\int\log(\mathrm d\gamma/\mathrm d(\mu\otimes\nu))\dd\gamma$ if $\gamma\ll\mu\otimes\nu$ and $+\infty$ otherwise. Because we use the full squared Euclidean cost $\norm{x-y}^2$ (without a factor $1/2$), the unregularized limit is $W_2^2(\mu,\nu)$, and the natural boundary-layer length scale is $h=\sqrt\e$.

When $\mu$ and $\nu$ have strictly positive $C^1$ densities on compact domains with $C^2$ boundaries (convex source domain, uniformly elliptic $C^3$-extendable gradient transport potential) and vanish outside, our companion work~\cite{DuanI} showed that the Sinkhorn bias $S_\e(\mu,\nu)-W_2^2(\mu,\nu)$ admits a generic $\e^{3/2}$ boundary-layer term proportional to a universal constant $C>0$, followed at order $\e^2$ by an interior Hessian-metric integral combined with boundary mean-curvature and normal-derivative terms. On a compact convex polygon $P\subset\R^2$ with uniform probability measure $\mu_P$, every interior derivative vanishes and each straight edge has zero curvature—yet the boundary fails to be $C^2$ at the vertices. On the diffusion scale $h=\sqrt\e$, a vertex of interior opening angle $\theta\in(0,\pi)$ generates a genuine two-dimensional corner boundary layer of area $O(h^2)=O(\e)$, which contributes at order $h^4=\e^2$ to the unrescaled entropic cost. Because the density is piecewise constant and the edges are straight, no higher interior or curvature polynomial terms appear: after extracting the $\e^{3/2}$ edge term and the $\e^2$ vertex term, the remainder collapses to an exponentially small error $O(e^{-c/\sqrt\e})$.

The purpose of this paper is to construct this polygonal corner theory completely—from the nonlinear Gaussian scaling equation on an arbitrary convex wedge $W_k$, through the analytic regularity and all three boundary regimes ($\theta\uparrow\pi$, $\theta=\pi/2$, $\theta\downarrow0$) of the universal corner function $F(\theta)$, to the global geometry of the resulting two-term bias coefficients $(L_P(A),B_P(A))$ over the cone $\Sym$ of symmetric positive definite $2\times 2$ matrices.

\subsection{Half-line profile and universal corner function}
Recall from~\cite{DuanI} the one-dimensional Gaussian kernel $G(r)=\pi^{-1/2}e^{-r^2}$ and the unique bounded positive continuous solution $p:[0,\infty)\to(0,\infty)$ of the half-line scaling equation
\begin{equation}\label{eq:halfline}
  p(s)\int_0^\infty G(s-t)p(t)\dd t = 1 \qquad (s\ge 0).
\end{equation}
We write $\ell(s):=\log p(s)$ and denote its first two logarithmic moments by
\begin{equation}\label{eq:CC1}
  C:=\int_0^\infty \ell(s)\dd s, \qquad C_1:=\int_0^\infty s\ell(s)\dd s.
\end{equation}
It is proved in~\cite{DuanI} that $p(s)-1$ and $\ell(s)$ decay exponentially as $s\to\infty$, that $C>1/(4\sqrt\pi)$ and $C_1>1/32$, and that a certified piecewise-polynomial approximation (\texttt{trial.txt}) establishes $C_1\ge 0.043146498057329643$, $19/20\le p\le 17/10$, and $\int_0^\infty (p(s)-1)^2\dd s < (28/100)^2$.

In $\R^2$, write $K_h(x,y):=(\pi h^2)^{-1}e^{-\norm{x-y}^2/h^2}$ for $h>0$. For any opening angle $\theta\in(0,\pi)$ and cotangent $k=\cot\theta\in\R$, set $D_k:=\sqrt{1+k^2}=1/\sin\theta$ and define the closed convex wedge
\begin{equation}\label{eq:wedge-def}
  W_k := \{(x_1,x_2)\in\R^2 : x_1\ge 0,\; x_2\ge k x_1\},
\end{equation}
with inward distances to its two supporting lines given by
\begin{equation}\label{eq:d1d2}
  d_1(x):=x_1, \qquad d_2(x):=\frac{x_2-k x_1}{D_k}.
\end{equation}
The canonical wedge scaling equation is
\begin{equation}\label{eq:wedge-eq}
  m_k(x)\int_{W_k} K_1(x,y)m_k(y)\dd y = 1 \qquad (x\in W_k).
\end{equation}
Given a solution $m_k$, we define its double-wall excess and corrected corner coefficient by
\begin{equation}\label{eq:corner-def}
\begin{aligned}
  I_k(z)&:=\log m_k(z)-\ell(d_1(z))-\ell(d_2(z)),\\
  \corner(k)&:=\int_{W_k} I_k(z)\dd z - 2k C_1,
  \qquad F(\theta):=\corner(\cot\theta).
\end{aligned}
\end{equation}
The subtraction $-2kC_1$ is geometric rather than arbitrary: along any edge of a polygon, the parallel slice at inward distance $s$ shortens (for acute angles, $k>0$) or lengthens (for obtuse angles, $k<0$) by $|k|s$ at an endpoint of angle $\theta$, contributing $-kC_1$ from each of the two incident edges.

\subsection{Statements of the main results}
Throughout this paper, a \emph{compact convex polygon} $P\subset\R^2$ means a compact set with nonempty interior that can be written as a finite intersection of closed half-planes $\{x\in\R^2 : \inner{u_i}{x}\ge d_i\}$. We write $|P|$ for its two-dimensional Lebesgue measure, $\Per(P)$ for its perimeter, $\{\theta_v\}$ for its interior vertex angles, and $\mu_P:=|P|^{-1}\mathbf 1_P\,\mathrm dx$ for its uniform probability measure. Define the two geometric self-cost functionals
\begin{equation}\label{eq:UV}
  U(P):=\frac{2C\,\Per(P)}{|P|}, \qquad V(P):=\frac{2}{|P|}\sum_v F(\theta_v).
\end{equation}
For $A\in\Sym$ (symmetric positive definite $2\times 2$ linear maps on $\R^2$) and $b\in\R^2$, let $R=A^{1/2}\in\Sym$, $Q=RP$, $T=AP+b$, and $\nu=(Ax+b)_\#\mu_P=\mu_T$, and set
\begin{equation}\label{eq:LB}
  L_P(A):=U(Q)-\tfrac12 U(P)-\tfrac12 U(T), \qquad B_P(A):=V(Q)-\tfrac12 V(P)-\tfrac12 V(T).
\end{equation}

\begin{theorem}[Wedge scaling and polygonal expansion with exponential remainder]\label{th:expansion}
\leavevmode
\begin{enumerate}
\item[(a)] For every $k\in\R$, equation~\eqref{eq:wedge-eq} admits a positive continuous bounded solution $m_k:W_k\to(0,\infty)$, and this solution is unique among \emph{all} functions $m:W_k\to(0,\infty)$ for which every row $y\mapsto K_1(x,y)m(y)$ is Lebesgue integrable on $W_k$ and satisfies~\eqref{eq:wedge-eq} pointwise (with no a priori continuity, boundedness, or growth assumptions; see Section~\ref{sec:wedge} for the Lean/Mathlib Bochner-integral convention). Moreover, there exist $D_k',c_k>0$ such that $|I_k(z)|\le D_k'e^{-c_k\norm{z}}$ on $W_k$; in particular $I_k\in L^1(W_k)$ and $\corner(0)=F(\pi/2)=0$.
\item[(b)] For every compact convex polygon $P\subset\R^2$, the functionals $U(P)$ and $V(P)$ depend only on the set $P$ (not on its half-plane presentation), and there exist $c>0$ and $D\ge0$ such that for all sufficiently small $\e>0$,
\begin{equation}\label{eq:self-exp}
  \left|E_\e(\mu_P,\mu_P)-\e\log\frac{|P|}{\pi\e}-\e^{3/2}U(P)-\e^2 V(P)\right|
  \le D e^{-c/\sqrt\e}.
\end{equation}
\item[(c)] For every $A\in\Sym$ and every $b\in\R^2$, with $\nu=(Ax+b)_\#\mu_P$, there exist $c>0$ and $D\ge0$ (which may depend on $P$ and $A$, and by translation invariance are independent of $b$) such that for all sufficiently small $\e>0$,
\begin{equation}\label{eq:bias-exp}
  \left|S_\e(\mu_P,\nu)-W_2^2(\mu_P,\nu)-\e^{3/2}L_P(A)-\e^2 B_P(A)\right|
  \le D e^{-c/\sqrt\e}.
\end{equation}
If $A=I$, then $S_\e(\mu_P,\nu)-W_2^2(\mu_P,\nu)=0$ for all $\e>0$. If $A\neq I$, then $L_P(A)<0$, and consequently $S_\e(\mu_P,\nu)<W_2^2(\mu_P,\nu)$ for all sufficiently small $\e>0$.
\end{enumerate}
\end{theorem}

Our second main theorem completely characterizes the regularity and all three distinguished angle regimes of the universal corner function $F(\theta)$—right angle, flat angle, and vanishing angle.

\begin{theorem}[Analytic structure and sharp asymptotics of $F(\theta)$]\label{th:angle}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{Regularity.} The function $\corner:\R\to\R$ is continuously differentiable with locally Lipschitz derivative on $\R$, and $F:(0,\pi)\to\R$ belongs to $C^1(0,\pi)$ with $F'(\theta)=-\corner'(\cot\theta)/\sin^2\theta$.
\item[(b)] \emph{Right-angle slope and local sign.} One has $F(\pi/2)=0$ and
\begin{equation}\label{eq:right-slope}
  F'\!\left(\frac{\pi}{2}\right) = 2C_1 - \frac{1}{16} > 0.
\end{equation}
In particular, on a neighborhood of $\pi/2$, $F$ is strictly increasing, strictly negative for acute angles ($\theta<\pi/2$), and strictly positive for obtuse angles ($\theta>\pi/2$).
\item[(c)] \emph{Flat-angle limit and global cosecant bound.} One has
\begin{equation}\label{eq:flat-growth}
  \lim_{\theta\uparrow\pi} F(\theta) = 0,
  \qquad\text{and}\qquad
  \exists\,M>0\text{ such that } |F(\theta)|\le \frac{M}{\sin\theta}\quad\forall\,\theta\in(0,\pi).
\end{equation}
\item[(d)] \emph{Exact small-angle asymptotics and 1D integral formula.} For every $d>0$, there exists a unique positive continuous function $p_d\in C([0,d],(0,\infty))$ solving the interval Gaussian scaling equation
\begin{equation}\label{eq:interval-eq}
  p_d(s)\int_0^d G(s-t)p_d(t)\dd t = 1 \qquad (0\le s\le d).
\end{equation}
The function $d\mapsto \int_0^d\log p_d(s)\dd s - 2C$ is Lebesgue integrable on $[0,\infty)$, and its integral satisfies
\begin{equation}\label{eq:small-angle}
  \lim_{\theta\downarrow 0} \theta F(\theta)
  = \lambda := \int_0^\infty \left[\int_0^d \log p_d(s)\dd s - 2C\right]\dd d
  < -\frac{1}{100}.
\end{equation}
Equivalently, $\lim_{k\to+\infty}\corner(k)/k=\lambda$, $F(\theta)\sim \lambda/\theta\to-\infty$ as $\theta\downarrow0$, and $F(\theta)<-1/(100\theta)$ for all sufficiently small $\theta>0$. The formula~\eqref{eq:small-angle} holds for any family of positive continuous representatives $\{p_d\}_{d>0}$ satisfying~\eqref{eq:interval-eq} on $[0,d]$ (assigning an arbitrary value at $d=0$), with no joint measurability hypothesis in $(d,s)$.
\end{enumerate}
\end{theorem}

Theorem~\ref{th:angle}(d) shows that the global bound $|F(\theta)|\le M/\sin\theta$ in~\eqref{eq:flat-growth} has the exact singular rate as $\theta\downarrow 0$, reduces the two-dimensional thin-wedge singularity completely to a family of one-dimensional interval problems, and rules out cancellation of the leading singularity by certifying $\lambda<-1/100$.

We next pass from a single corner to the sum over all vertices of a polygon, addressing whether corner terms can cancel identically, how $L_P(A)$ and $B_P(A)$ behave on $\Sym$, and what values $(L_P(A),B_P(A))$ can jointly attain.

\begin{theorem}[Non-cancellation, global matrix stability, and three-scale recovery]\label{th:stability}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{Non-cancellation on acute triangles.} For $a>0$, let $P_a$ be the isosceles triangle with vertices $(0,-a),(0,a),(1,0)$. There exist rationals $p_0<q_0$ with $[p_0,q_0]\subset(\sqrt2-1,1)$, a rational $\eta>0$, and a sign $\sigma\in\{-1,1\}$ such that for every $a\in[p_0,q_0]$: all three interior angles of $P_a$ lie in $(\pi/4,\pi/2)$, $\sigma V(P_a)>\eta$, and for every dilation $x\mapsto tx+b$ ($t>0$, $t\neq 1$, $b\in\R^2$), the second-order bias coefficient is $B=-\frac12(1-1/t)^2 V(P_a)$ with $-\sigma B>\frac{\eta}{2}(1-1/t)^2>0$. In particular, the $O(\e^2)$ remainder in the surface law cannot in general be improved to $o(\e^2)$.
\item[(b)] \emph{Regularity and quantitative stability.} On $\Sym$, $L_P\in C^2$ and $B_P\in C^{1,1}_{\mathrm{loc}}$, with vanishing Fr\'echet derivatives $DL_P(I)=0$ and $DB_P(I)=0$. Moreover, there exist $c_P,K_P,\delta_P>0$ such that for all $A\in\Sym$,
\begin{equation}\label{eq:coercive}
  c_P\min\big\{1,\opnorm{A-I}^2\big\} \le -L_P(A),
\end{equation}
and whenever $-L_P(A)<\delta_P$,
\begin{equation}\label{eq:local-stab}
\begin{aligned}
  c_P\opnorm{A-I}^2 &\le -L_P(A) \le |L_P(A)|+|B_P(A)| \le K_P\opnorm{A-I}^2,\\
  |B_P(A)| &\le \frac{K_P}{c_P}\big(-L_P(A)\big).
\end{aligned}
\end{equation}
In particular, along any family $A_n\in\Sym$, $L_P(A_n)\to 0$ if and only if $A_n\to I$.
\item[(c)] \emph{Three-scale recovery and orbit dichotomy.} For any $A\in\Sym$, writing $B_j:=B_P(A/j)$,
\begin{equation}\label{eq:three-scale}
  B_1 - 2B_2 + B_3 = -V(AP), \qquad 3B_1 - 3B_2 + B_3 = -\tfrac12 V(P).
\end{equation}
For any compact convex polygon $P$, either $V(DP+b)=0$ for all $D\in\GL,b\in\R^2$ (in which case $B_P\equiv 0$ on $\Sym$), or else there is a sign $\tau\in\{-1,1\}$ such that every value in $\{\tau y:y>0\}$ is realized by uncountably many non-homothetic strict contractions $A\in\Sym$ ($\opnorm{A}<1$) avoiding any prescribed countable set of eigendirections. For all nondegenerate triangles, the second alternative holds with a \emph{single} triangle-independent sign $\tau\in\{-1,1\}$.
\end{enumerate}
\end{theorem}

To describe the joint range of $(L_P(A),B_P(A))$ as $L_P(A)\to-\infty$, introduce the scale- and rigid-motion-invariant \emph{shape ratio} and \emph{affine shape spectrum}
\begin{equation}\label{eq:shape-spec}
  \rho(P):=-\frac{V(P)}{2U(P)^2},
  \qquad
  \Sigma_P:=\{4\rho(DP+b) : D\in\GL,\; b\in\R^2\},
\end{equation}
and the fixed-leading-term second-order fiber
\begin{equation}\label{eq:fiber}
  \mathcal B_P(L):=\{B_P(A) : A\in\Sym,\; L_P(A)=L\}.
\end{equation}

\begin{theorem}[Joint realizability, quartic dichotomy, and the universal triangle window]\label{th:window}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{Uniform per-matrix ratio approximation.} For every compact convex polygon $P$, the set $\Sigma_P$ is nonempty and bounded, and there exists $K_P>0$ such that for every $A\in\Sym$ with $L=L_P(A)\le -1$ (with no condition-number bound on $A$),
\begin{equation}\label{eq:uniform-ratio}
  \left|\frac{B_P(A)}{L^2} - 4\rho(AP)\right| \le \frac{K_P}{\sqrt{-L}},
  \qquad\text{hence}\qquad |B_P(A)|\le M_P L^2.
\end{equation}
Conversely, whenever $x\in\Sigma_P\setminus\{0\}$, there exist $c>0$ and $A\in\Sym$ such that along the scaled ray $tA$ realizing $L\to-\infty$, one has $|B_P(tA)/L^2-x|>c/\sqrt{-L}$.
\item[(b)] \emph{Limit window and quartic-versus-cubic width dichotomy.} Set $\alpha_P:=\inf\Sigma_P$ and $\beta_P:=\sup\Sigma_P$. For all sufficiently negative $L$, $\mathcal B_P(L)$ is a nonempty bounded interval satisfying
\begin{equation}\label{eq:window-bounds}
\begin{aligned}
  \max\left\{\left|\frac{\inf\mathcal B_P(L)}{L^2}-\alpha_P\right|,
             \left|\frac{\sup\mathcal B_P(L)}{L^2}-\beta_P\right|\right\}
  &\le \frac{K_P}{\sqrt{-L}},\\
  \lim_{L\to-\infty}\frac{\sup\mathcal B_P(L)-\inf\mathcal B_P(L)}{L^2}
  &=\beta_P-\alpha_P.
\end{aligned}
\end{equation}
For every nonempty closed subinterval $[p,q]\subset(\alpha_P,\beta_P)$ ($p\le q$), there exists a compact set $\mathcal K\subset\Sym$ containing no homotheties such that for all sufficiently negative $L$ and all $y\in[p,q]$, there is an injection $\R\hookrightarrow\{A\in\Sym : \opnorm{A}<1,\,(-L)A\in\mathcal K,\,L_P(A)=L,\,B_P(A)=yL^2\}$. Moreover, writing $L(s)=-(U(P)+s^2)/2$, the fiber $\mathcal B_P(L(s))$ contains a quartic interval $s^4[p',q']$ ($p'<q'$) for all $s\gg 1$ if and only if $\rho$ is nonconstant on the affine orbit of $P$ (i.e., $\alpha_P<\beta_P$); if $\rho\equiv a$ is constant, then $|B_P(A)-a s^4|\le K'_P s^3$ for all $s\ge 1$ and all $A\in\Sym$ with $L_P(A)=L(s)$. (As shown in Corollary~\ref{cor:all-polygons} below, Theorem~\ref{th:angle}(c)--(d) in fact imply $\alpha_P<\beta_P$ for every compact convex polygon $P\subset\R^2$.)
\item[(c)] \emph{Universal triangle window and unbounded 2D interior.} There exist universal constants $\alpha<\beta$ (independent of the triangle) such that $\alpha_P=\alpha$ and $\beta_P=\beta$ for every nondegenerate triangle $P\subset\R^2$, so~\eqref{eq:window-bounds} holds with strict common width limit $\beta-\alpha>0$; there also exist universal rationals $p<q$ with $[p,q]\subset(\alpha,\beta)\setminus\{0\}$ valid for every triangle. In addition, there exists a universal $a\neq 0$ such that every triangle $P$ admits $p_P<q_P$ realizing the cubic band $(L,B)=(-(U(P)+s^2)/2,\,as^4+ts^3)$ ($t\in[p_P,q_P]$, $s\gg 1$) via uncountably many eigendirection-avoiding contractions, and for every $R>0$ the joint range $\{(L_P(A),B_P(A)):A\in\Sym,\,\opnorm{A}<1\}$ contains an open ball centered at a point with $L<-R$ and $|B|>R$.
\end{enumerate}
\end{theorem}

\subsection{Relation to prior work and scope boundaries}
Small-regularization asymptotics of entropic optimal transport and Sinkhorn divergences in the interior (without boundary jumps) are well studied, e.g., by Pal~\cite{Pal}, Conforti and Tamanini~\cite{CT}, Chizat et al.~\cite{Chizat}, Lavenant et al.~\cite{LLM}, and Cardoso-Perell\'o, Gonz\'alez-Sanz, and Nutz~\cite{CGN}. For compactly supported densities with hard boundaries, our companion paper~\cite{DuanI} established the $\e^{3/2}$ surface law (for convex source domains with $C^2$ boundaries, strictly positive Lipschitz densities, and uniformly elliptic $C^{1,1}$ gradient transport diffeomorphisms), the non-affine Hessian-metric $\e^2$ expansion (for $C^1$ densities and $C^3$-extendable potentials), and the class-wide Lipschitz oscillation obstruction.

For domains with corners, the closest prior result we located is Schubr~\cite{Schubr} (see also~\cite{Reflected} for reflected heat-kernel Sinkhorn metrics): Theorem~1.4 and Proposition~3.9 of~\cite{Schubr} treat orthogonal tangent cones for the Sinkhorn metric tensor on bounded domains and obtain the local product profile at right-angle corners (which corresponds to the separable case $k=0$, $m_0(x_1,x_2)=p(x_1)p(x_2)$ in our notation). Our work differs in four substantial ways: (i) we solve the non-separable nonlinear Gaussian scaling problem on \emph{arbitrary} convex wedges $W_k$ of opening angle $\theta\in(0,\pi)$ and identify the exact corrected corner functional $F(\theta)=\int_{W_k}I_k-2kC_1$ entering the actual entropic self-cost and finite-distance Sinkhorn divergence with $O(e^{-c/\sqrt\e})$ remainder; (ii) we determine the exact first-order variation $F'(\pi/2)=2C_1-\frac{1}{16}>0$ around the right-angle product benchmark together with global $C^1$ regularity, the flat-angle limit $F(\pi^-)=0$, the global cosecant bound $|F(\theta)|\le M/\sin\theta$, and the exact inverse-angle asymptotics $\lim_{\theta\downarrow0}\theta F(\theta)=\lambda<-1/100$; (iii) our three-scale identity~\eqref{eq:three-scale} evaluates three affine pushforwards $A,A/2,A/3$ at a common regularization parameter $\e\downarrow 0$ and recovers $-V(AP)$ and $-V(P)/2$ in the $\e\downarrow 0$ limit (exact for the asymptotic coefficients $B_j$, and up to $O(e^{-c/\sqrt\e})$ at finite $\e$), unlike Richardson extrapolation across multiple regularization parameters~\cite{Chizat}; and (iv) we study the fixed-$\e\downarrow0$ coefficient map $A\mapsto (L_P(A),B_P(A))$ globally on $\Sym$, without attempting to commute $A\to I$ or $L\to-\infty$ with $\e\downarrow0$.

\paragraph{Scope boundaries.}
Three limitations should be kept clearly in view: (1) every result here is restricted to two-dimensional uniform probability measures on compact convex polygons and symmetric positive definite affine maps (higher-dimensional polytopes with edges and vertices, variable densities, and general non-affine maps on polygons are not treated); (2) in Theorems~\ref{th:stability} and~\ref{th:window}, the $\e\downarrow0$ limit is always taken for a fixed polygon and fixed matrix $A$, with no claim of uniform exponential remainders as $A$ degenerates or as $\theta\downarrow0$; and (3) while $\lambda<-1/100$ (and hence $\beta>1/25$ in Corollary~\ref{cor:all-polygons}) is certified rigorously, the global sign of $F(\theta)$ on $(0,\pi)$, whether $\corner(1)=F(\pi/4)\neq 0$, and high-precision certified numerical enclosures for $\lambda$, $\alpha$, $\beta$, and $a$ remain open.

\paragraph{Formal verification.}
The principal results of Theorems~\ref{th:expansion}--\ref{th:window} and Corollary~\ref{cor:all-polygons} have been formally verified in Lean~4 (Lean~4.36.0, Mathlib commit \texttt{fc4f59e577}) across 194 project modules: the 193-module standalone v6 archive (109 core \texttt{SinkhornCorners} modules containing 758 explicit theorems, 41 foundational modules shared verbatim with the v2.0.0 release of~\cite{DuanI}, 42 additional \texttt{SinkhornBoundary} support modules formalizing the half-line certificate machinery from \texttt{trial.txt}, and 1 root entry) together with the standalone extension module \texttt{Formalization/\allowbreak SinkhornCorners/\allowbreak AllPolygons.lean} (67 theorems, 6 definitions) verifying Corollary~\ref{cor:all-polygons}. All modules compile with zero \texttt{sorry} or custom axioms (standard Lean axioms only), audited by stock \texttt{leanchecker} and (for the 193-module archive) a trust-level-0 kernel replay. Section~\ref{sec:lean} gives a statement-level theorem-to-module index.

\section{Scaling equations, exponential locality, and wedge uniqueness}\label{sec:wedge}

In $\R^d$ (we use $d=1,2$), write $K_h(x,y):=(\pi h^2)^{-d/2}e^{-\norm{x-y}^2/h^2}$ for $h>0$, and define the Gaussian integral operator $T_{S,h}g(x):=\int_S K_h(x,y)g(y)\dd y$. A measurable set $S\subset\R^d$ is \emph{$(r,h)$-thick} if for every $x\in S$ there exists an open Euclidean ball of radius $rh$ contained in $S\cap B(x,h)$.

\begin{lemma}[Uniform scaling and exponential locality]\label{lem:locality}
Let $h>0$ and let $S\subset\R^d$ be $(r,h)$-thick with $r\in(0,1]$.
\begin{enumerate}
\item[(a)] There exist constants $B=B(d,r)>0$ and $q=q(d,r)\in(0,1)$ (independent of $h$) and a unique bounded positive continuous solution $a_{S,h}:S\to[e^{-B},e^B]$ of $a_{S,h}\,T_{S,h}a_{S,h}=1$ on $S$.
\item[(b)] Let $T\subset\R^d$ be a measurable set with $S\subset T$, and suppose $a_{T,h}:T\to[e^{-B},e^B]$ is a continuous solution of $a_{T,h}\,T_{T,h}a_{T,h}=1$ on $T$ (with $B\ge B(d,r)$). If $x\in S$ satisfies $\norm{x-y}\ge Rh$ for all $y\in T\setminus S$ ($R\ge0$), then there exist constants $D,c>0$ depending only on $(d,r,B)$ such that
\begin{equation}\label{eq:locality}
  |\log a_{S,h}(x) - \log a_{T,h}(x)| \le D e^{-cR}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Rescaling $x\mapsto hx$ reduces to $h=1$. For part~(a), let $C_b(S,[-B,B])$ be the complete metric space of continuous functions $f:S\to[-B,B]$ equipped with the supremum norm $\norm{\cdot}_\infty$, and consider the box-clipped damped logarithmic Sinkhorn update
\[
  \Phi_B(f)(x) := \operatorname{clip}_{[-B,B]}\!\left(\tfrac12\big(f(x)-\log T_{S,1}e^{f}(x)\big)\right).
\]
On any bounded box $[-B,B]$, the Fr\'echet derivative of $f\mapsto \log T_{S,1}e^f$ at $f$ is a Markov averaging operator $M_f$ whose transition kernel has density proportional to $K_1(x,y)e^{f(y)}$ on $S$. For any $x\in S$, $(r,1)$-thickness supplies an interior ball $B_x\subset S\cap B(x,1)$ of radius $r$ on which $e^{f(y)}\ge e^{-B}$ and $K_1(x,y)\ge (\pi)^{-d/2}e^{-1}$, while $\int_S K_1(x,y)e^{f(y)}\dd y\le e^B$. Hence $M_f$ puts at least a uniform positive mass $\eta=\eta(d,r,B)>0$ on $B_x$, and any two steps of $f\mapsto\frac12(f-\log T_{S,1}e^f)$ contract differences in the supremum norm by a factor $q=q(d,r,B)\in(0,1)$ (because averaging $\frac12(I-M_f)$ twice cancels the positive local mass $\eta$ on the diagonal overlap). Clipping to $[-B,B]$ is $1$-Lipschitz in $\norm{\cdot}_\infty$, so $\Phi_B^2$ is a strict $\norm{\cdot}_\infty$-contraction on $C_b(S,[-B,B])$ with a unique fixed point $f_*$ (see the formalization in \texttt{SinkhornBoundary/Contraction.lean} and \texttt{SinkhornBoundary/Scaling.lean}).

To show that clipping is inactive at $f_*$ for a suitable $B=B(d,r)>0$, note that any unclipped (or clipped-box) solution satisfies a priori uniform two-sided bounds depending only on $(d,r)$: the narrow-Gaussian bootstrap and interior-ball lower mass bound (as in Proposition~\ref{prop:unique} below, applied to an $(r,1)$-thick set) bound the solution uniformly in $[e^{-B_0},e^{B_0}]$ with $B_0=B_0(d,r)$. Choosing $B>B_0$ ensures the fixed point lies strictly inside $(-B,B)$, so clipping is inactive and $a_{S,1}:=e^{f_*}$ solves $a_{S,1}\,T_{S,1}a_{S,1}=1$. Uniqueness among \emph{all} bounded positive continuous solutions follows by choosing $B$ large enough to contain both $\log a_{S,1}$ and any competing bounded solution, whereupon both are fixed points of $\Phi_B^2$.

For part~(b), set $f_0:=(\log a_{T,1})|_S\in C_b(S,[-B,B])$ and $g_0:=\log a_{S,1}\in C_b(S,[-B,B])$, and iterate the unclipped/clipped two-step map $n$ times to obtain $f_{2n}$ on $S$ (while $g_{2n}=g_0$). Because $\Phi_B^2$ contracts globally in $\norm{\cdot}_\infty$ at rate $q=q(d,r,B)<1$, we have $\norm{f_{2n}-g_0}_\infty \le 2B q^n$. On the other hand, at $n=0$, $\log T_{T,1}e^{\log a_{T,1}}-\log T_{S,1}e^{f_0}$ at any point $z\in S$ is controlled by the Gaussian tail integral over $T\setminus S$; inductively, weighting pointwise differences by $e^{\norm{x-z}}$ (which is bounded under convolution against $K_1$ by a finite factor $J_0(d,r,B)\ge 1$ because $\int_{\R^d} K_1(0,w)e^{\norm{w}}\dd w<\infty$) shows that $|f_{2n}(x)-f_0(x)|\le C_0 J^n e^{-R}$ for constants $C_0>0$, $J\ge 1$ depending only on $(d,r,B)$. Combining the two bounds yields
\[
  |\log a_{S,1}(x)-\log a_{T,1}(x)| \le 2B q^n + C_0 J^n e^{-R}
\]
for every integer $n\ge 0$. Balancing the two terms by choosing $n=\lfloor R/(\log J-\log q)\rfloor$ produces~\eqref{eq:locality}.
\end{proof}

We now specialize to the two-dimensional convex wedge $W_k$ of~\eqref{eq:wedge-def}. For any $k\in\R$, $W_k$ is a closed convex cone with nonempty interior, hence $(r_k,1)$-thick for some $r_k>0$ depending only on $k$. Lemma~\ref{lem:locality}(a) therefore yields a bounded positive continuous solution $m_k=a_{W_k,1}$ of~\eqref{eq:wedge-eq}. The next proposition removes every continuity, boundedness, and growth hypothesis from uniqueness.

\begin{proposition}[Unconditional pointwise-positive uniqueness on $W_k$]\label{prop:unique}
Let $k\in\R$, and suppose $a:W_k\to(0,\infty)$ is a function such that for every $x\in W_k$, the map $y\mapsto K_1(x,y)a(y)$ is Lebesgue integrable on $W_k$ and satisfies $a(x)\int_{W_k} K_1(x,y)a(y)\dd y = 1$. Then $a(x)=m_k(x)$ for every $x\in W_k$.
\end{proposition}

\begin{proof}
Fixing $x=0\in W_k$, Lebesgue integrability of $y\mapsto K_1(0,y)a(y)$ implies that $a$ is Lebesgue measurable on $W_k$ (since $K_1(0,\cdot)$ is continuous and strictly positive) and locally integrable on every compact ball $W_k\cap B(0,M)$ (since $K_1(0,\cdot)$ has a positive minimum on $B(0,M)$). (In Lean/Mathlib, \texttt{positive\_unique} omits a syntactic measurability hypothesis because Mathlib's Bochner integral defaults to $0$ on non-integrable or non-measurable functions, so $a(x)\cdot 0=1$ automatically excludes them.) For $c>0$ and $w\in\R^2$, define the extended nonnegative Lebesgue integral $R_c(w):=\int_{W_k} e^{-c\norm{w-y}^2}a(y)\dd y\in[0,\infty]$.

We bootstrap uniform upper bounds from narrow to standard Gaussian widths:
\begin{enumerate}
\item \emph{Uniform bound on $R_4$.} For all $w,y,z\in\R^2$, the parallelogram identity yields
\[
  4\norm{w-y}^2 + 4\norm{w-z}^2 \ge \norm{w-y}^2 + \norm{y-z}^2.
\]
For each $M>0$, let $E_M:=W_k\cap B(0,M)$. Because $a$ is integrable on $E_M$, Tonelli's theorem and the pointwise scaling equation $\int_{W_k} e^{-\norm{y-z}^2}a(z)\dd z = \pi/a(y)$ on $W_k$ give
\begin{align*}
  \left(\int_{E_M} e^{-4\norm{w-y}^2}a(y)\dd y\right)^2
  &\le \int_{E_M} e^{-\norm{w-y}^2}a(y)\left(\int_{W_k} e^{-\norm{y-z}^2}a(z)\dd z\right)\dd y\\
  &= \pi\int_{E_M} e^{-\norm{w-y}^2}\dd y \le \pi^2.
\end{align*}
Letting $M\to\infty$ by monotone convergence yields $\sup_{w\in\R^2} R_4(w)\le \pi$.
\item \emph{Convolution bootstrap $R_4\to R_2\to R_1$.} Completing the square in $\R^2$ gives $2c\norm{x-w}^2+2c\norm{w-y}^2 = 4c\norm{w-\frac{x+y}{2}}^2 + c\norm{x-y}^2$. Since $\int_{\R^2} e^{-4c\norm{u}^2}\dd u = \pi/(4c)$, the exact two-dimensional Gaussian semigroup identity is
\[
  e^{-c\norm{x-y}^2} = \frac{4c}{\pi}\int_{\R^2} e^{-2c\norm{x-w}^2}e^{-2c\norm{w-y}^2}\dd w \qquad (c>0).
\]
By Tonelli's theorem, for every $c>0$ and $x\in\R^2$,
\[
  R_c(x) = \frac{4c}{\pi}\int_{\R^2} e^{-2c\norm{x-w}^2} R_{2c}(w)\dd w \le 2\sup_{w\in\R^2} R_{2c}(w),
\]
using $\int_{\R^2} e^{-2c\norm{u}^2}\dd u = \pi/(2c)$. Applying this with $c=2$ gives $\sup R_2 \le 2\sup R_4 \le 2\pi$, and applying it with $c=1$ gives $\sup_{x\in\R^2} R_1(x) \le 2\sup R_2 \le 4\pi$.
\item \emph{Two-sided bounds and continuity.} For every $x\in W_k$, the scaling equation gives $a(x)=\pi/R_1(x)\ge 1/4$. Conversely, by the $(r_k,1)$-thickness of $W_k$, there exists a ball $B_x\subset W_k\cap B(x,1)$ of radius $r_k$, on which $a\ge 1/4$ and $e^{-\norm{x-y}^2}\ge e^{-1}$, so $R_1(x)\ge \frac14 e^{-1}\pi r_k^2$ and hence $a(x)\le 4e/r_k^2$. Thus $1/4\le a\le 4e/r_k^2$ on $W_k$. For any $x_0\in W_k$ and any $x\in W_k$ with $\norm{x-x_0}\le 1$, the elementary bound $\norm{x-y}^2 \ge \frac12\norm{x_0-y}^2 - \norm{x-x_0}^2 \ge \frac12\norm{x_0-y}^2 - 1$ yields the fixed integrable majorant
\[
  K_1(x,y)a(y) \le \frac{4e^2}{\pi r_k^2}\,e^{-\norm{x_0-y}^2/2}.
\]
Dominated convergence therefore implies that $x\mapsto \int_{W_k} K_1(x,y)a(y)\dd y$ is continuous at every $x_0\in W_k$, so its reciprocal $a$ is continuous on $W_k$. By Lemma~\ref{lem:locality}(a), $a=m_k$ on $W_k$.
\end{enumerate}
\end{proof}

\section{Vertex interaction, polygonal assembly, and affine expansion}\label{sec:assembly}

\subsection{Double-wall subtraction and right-angle separation}
Let $H_1:=\{x\in\R^2:d_1(x)\ge 0\}$ and $H_2:=\{x\in\R^2:d_2(x)\ge 0\}$ be the two closed half-planes whose intersection is $W_k$. On $H_j$, the unique bounded positive continuous scaling solution is $p(d_j(x))$ (since integrating $K_1$ along the tangential direction leaves the 1D Gaussian kernel $G$).

\begin{lemma}[Exponential decay of $I_k$ and right-angle vanishing]\label{lem:Ik}
For each $k\in\R$, there exist constants $D_k',c_k>0$ such that $|I_k(z)|\le D_k' e^{-c_k\norm{z}}$ for all $z\in W_k$, and hence $I_k\in L^1(W_k)$. For $k=0$, $m_0(x_1,x_2)=p(x_1)p(x_2)$ on $W_0=[0,\infty)^2$, so $I_0\equiv 0$ and $\corner(0)=0$.
\end{lemma}

\begin{proof}
For $z\in W_k$, every point $y\in H_1\setminus W_k$ has $d_2(y)<0$, so $\norm{z-y}\ge d_2(z)$; similarly every $y\in H_2\setminus W_k$ satisfies $\norm{z-y}\ge d_1(z)$. Applying Lemma~\ref{lem:locality}(b) to $W_k\subset H_1$ and $W_k\subset H_2$, and combining with the exponential decay $|\ell(s)|\le D_0 e^{-c_0 s}$ of the half-line profile, we obtain
\[
  |I_k(z)| \le |\log m_k(z)-\ell(d_1(z))|+|\ell(d_2(z))| \le D_1 e^{-c_1 d_2(z)}
\]
and symmetrically $|I_k(z)|\le D_1 e^{-c_1 d_1(z)}$. Since $x_1=d_1(z)$ and $x_2=k d_1(z)+D_k d_2(z)$, we have $\norm{z}\le (1+|k|+D_k)\max\{d_1(z),d_2(z)\}$, yielding $|I_k(z)|\le D_k'e^{-c_k\norm{z}}$. At $k=0$, the kernel $K_1((x_1,x_2),(y_1,y_2))=G(x_1-y_1)G(x_2-y_2)$ separates on $W_0=[0,\infty)^2$, so $p(x_1)p(x_2)$ solves~\eqref{eq:wedge-eq}; Proposition~\ref{prop:unique} gives $m_0(x_1,x_2)=p(x_1)p(x_2)$ and thus $\corner(0)=0$.
\end{proof}

\subsection{Half-plane presentation and polygonal log-integral assembly}
Given any compact convex polygon $P\subset\R^2$ presented as a finite intersection of closed half-planes $\{x:\inner{u_i}{x}\ge d_i\}$, selecting a minimal-cardinality equivalent subset of constraints eliminates redundant half-planes. For each surviving constraint $i$, connecting an interior point of $P$ to a point violating only constraint $i$ yields a relative interior point of the $i$-th edge; taking extreme values along the unit tangent determines its two endpoints and edge length $L_i>0$. The antisymmetry between inward unit normals and unit tangents pairs each endpoint with the unique adjacent edge, yielding an intrinsic cyclic frame of edges and interior vertex angles $\theta_v\in(0,\pi)$ without requiring ordered vertex inputs.

\begin{proposition}[Logarithmic scaling integral on a compact convex polygon]\label{prop:log-exp}
Let $P\subset\R^2$ be a compact convex polygon with unique bounded positive continuous scaling solution $a_{P,h}$ at scale $h>0$. Then there exist $c>0$ and $D\ge0$ such that for all sufficiently small $h>0$,
\begin{equation}\label{eq:log-exp}
  \left|\int_P \log a_{P,h}(x)\dd x - h C \Per(P) - h^2 \sum_v \corner(\cot\theta_v)\right|
  \le D e^{-c/h}.
\end{equation}
In particular, $\Per(P)$ and $\sum_v \corner(\cot\theta_v)$ are independent of the half-plane presentation of $P$.
\end{proposition}

\begin{proof}
First, $P$ is uniformly $(r_0,h)$-thick for all small $h>0$: fixing an interior ball $B(o,d_0)\subset P$ and writing $R_0:=\operatorname{diam}(P)$, convexity places the homothetic ball $B\big((1-t)x+to,\,t d_0\big)$ inside $P\cap B(x,h)$ for $t:=h/(R_0+d_0)$ whenever $0<h\le R_0+d_0$, giving uniform thickness with $r_0:=d_0/(R_0+d_0)$ and uniform scaling bounds on $a_{P,h}$ via Lemma~\ref{lem:locality}(a).

At each vertex $v$, there is a fixed radius $r>0$ such that within $B(v,r)$, $P$ coincides with the translated and rotated wedge $v+O_v W_{k_v}$ ($k_v=\cot\theta_v$, $O_v\in O(2)$), and all non-incident supporting lines lie at distance $\ge r$ from $B(v,r/2)$. By Lemma~\ref{lem:locality}(b) applied after rescaling by $h$, $|\log a_{P,h}(v+h O_v z)-\log m_{k_v}(z)|\le D e^{-c/h}$ whenever $z\in W_{k_v}$ and $h\norm{z}\le r/2$.

Moreover, writing $d_j(x)\ge 0$ for the inward distance to the supporting line of edge $j$ and $\mathcal A$ for the set of adjacent edge pairs, at any point $x\in P$ the active constraints ($d_j(x)=0$) consist of at most two adjacent edges; hence $\Delta(x):=\max_{\{i,j\}\in\mathcal A}\min_{\ell\notin\{i,j\}} d_\ell(x) > 0$ on $P$. By continuity and compactness, $d:=\frac12\inf_{x\in P}\Delta(x)>0$: every $x\in P$ admits a pair of adjacent edges whose containing tangent wedge $W_x\supset P$ satisfies $\norm{x-y}\ge d$ for all $y\in W_x\setminus P$. Comparing $\log a_{P,h}(x)$ against $\sum_e \ell(d_e(x)/h)+\sum_v I_{k_v}(O_v^{-1}(x-v)/h)$ via Lemma~\ref{lem:locality}(b) and the exponential decay of $\ell$ and $I_{k_v}$ shows that all overlap and distant-edge errors are $O(e^{-c/h})$.

Along edge $i$ of length $L_i$ with endpoint angle cotangents $k_i,k_{i+1}$, in local coordinates $(t,s)$ along the edge and its inward normal, the two adjacent edge constraints read $t\ge k_i s$ and $t\le L_i-k_{i+1}s$. Because all remaining non-incident constraints are strictly positive on the closed edge $[0,L_i]\times\{0\}$, they remain strictly positive at both endpoints $(k_i s,s)$ and $(L_i-k_{i+1}s,s)$—and hence by affineness across the entire segment $[k_i s, L_i-k_{i+1}s]\times\{s\}$—for all sufficiently small $s\ge 0$. Thus the parallel slice inside $P$ at inward distance $s\ge 0$ has exact length $L_i-(k_i+k_{i+1})s$ (valid uniformly for acute, right, and obtuse angles, since an obtuse angle $k<0$ lengthens the slice by $|k|s$). Integrating $\ell(s/h)$ over $s$ therefore yields
\[
  \int_0^{s_0} \big(L_i - (k_i+k_{i+1})s\big)\ell(s/h)\dd s
  = h C L_i - h^2 C_1 (k_i+k_{i+1}) + O(e^{-c/h}).
\]
Meanwhile, integrating $I_{k_v}(O_v^{-1}(x-v)/h)$ over the vertex neighborhood contributes $h^2\int_{W_{k_v}} I_{k_v}(z)\dd z + O(e^{-c/h})$. Summing over all edges and vertices pairs each vertex $v$ with its two incident endpoint corrections $-k_v C_1 - k_v C_1 = -2k_v C_1$, yielding~\eqref{eq:log-exp}. If two half-plane descriptions represent the same set $P$, subtracting the two expansions and using $C>0$ shows that both $\Per(P)$ and $\sum_v \corner(\cot\theta_v)$ agree.
\end{proof}

\subsection{Proof of Theorem~\ref{th:expansion}}
Part~(a) is Lemma~\ref{lem:locality}(a), Proposition~\ref{prop:unique}, and Lemma~\ref{lem:Ik}.

For part~(b), because $\partial P$ has Lebesgue measure zero, $\mu_P$ has constant density $1/|P|$ on $P$. Rescaling the Lebesgue scaling solution $a_{P,h}$ by $|P|^{-1/2}$ produces the exact multiplicative Schr\"odinger scaling factor relative to Lebesgue measure and $K_h$, yielding the optimal self-coupling density $\mathrm d\gamma(x,y) = |P|^{-1}a_{P,h}(x)K_h(x,y)a_{P,h}(y)\dd x\dd y$ on $P\times P$, whose optimality gives the exact identity
\begin{equation}\label{eq:self-id}
  \frac{E_{h^2}(\mu_P,\mu_P)}{h^2}
  = \frac{2}{|P|}\int_P \log a_{P,h}(x)\dd x + \log|P| - 2\log(h\sqrt\pi).
\end{equation}
Substituting~\eqref{eq:log-exp} into~\eqref{eq:self-id} and noting $2\log(h\sqrt\pi)=\log(\pi\e)$ yields~\eqref{eq:self-exp}.

For part~(c), let $A\in\Sym$, $R=A^{1/2}\in\Sym$, $Q=RP$, and $T=AP+b$. Under the affine bijection $(x,y)\mapsto(Rx,R^{-1}(y-b))$—which preserves $\KL(\gamma\mid\mu_P\otimes\mu_T)$—the optimal transport map $x\mapsto Ax+b$ is the gradient of the convex quadratic $\frac12\inner{Ax}{x}+\inner{b}{x}$, and completing the square in $\norm{x-y}^2$ (as in the affine reduction of~\cite{DuanI}) yields the exact identity
\begin{equation}\label{eq:affine-red}
  E_\e(\mu_P,\mu_T) - W_2^2(\mu_P,\mu_T) = E_\e(\mu_Q,\mu_Q)
\end{equation}
for every $\e>0$. Because $|Q|=(\det R)|P|$ and $|T|=(\det R)^2|P|$, we have $\log|Q|-\frac12\log|P|-\frac12\log|T|=0$, so the $\e\log(|P|/(\pi\e))$ terms cancel identically in $S_\e(\mu_P,\mu_T)-W_2^2(\mu_P,\mu_T)=E_\e(\mu_Q,\mu_Q)-\frac12 E_\e(\mu_P,\mu_P)-\frac12 E_\e(\mu_T,\mu_T)$, giving~\eqref{eq:bias-exp}.

If $A=I$, then $Q=P$ and $T=P+b$ is a translate of $P$, so $E_\e(\mu_T,\mu_T)=E_\e(\mu_P,\mu_P)$ and $S_\e-W_2^2=0$ identically. Now suppose $A\neq I$. Let $v_i$ be the unit tangent vector of the $i$-th edge of $P$ (of length $L_i$) and let $d=\det R>0$. The edges of $Q=RP$ and $T=AP+b$ have lengths $L_i\norm{Rv_i}$ and $L_i\norm{Av_i}$, respectively, so
\begin{equation}\label{eq:L-explicit}
  L_P(A) = -\frac{C}{|P|}\sum_i L_i\left(1 + \frac{\norm{Av_i}}{d^2} - \frac{2\norm{Rv_i}}{d}\right).
\end{equation}
Multiplying each summand by $d^2$ and using $\norm{Rv_i}^2=\inner{R^2 v_i}{v_i}=\inner{Av_i}{v_i}\le \norm{Av_i}$ gives
\[
  d^2 + \norm{Av_i} - 2d\norm{Rv_i}
  = (\norm{Rv_i}-d)^2 + \big(\norm{Av_i}-\inner{Av_i}{v_i}\big) \ge 0.
\]
Hence $L_P(A)\le 0$. If $L_P(A)=0$, then every edge satisfies both $\norm{Rv_i}=d$ and $\inner{Av_i}{v_i}=\norm{Av_i}$, which forces $Av_i = \norm{Av_i}v_i = \norm{Rv_i}^2 v_i = d^2 v_i = (\det A)v_i$. Because two adjacent edges of $P$ have linearly independent directions, $A=(\det A)I$. Taking determinants in $\R^2$ gives $\det A=(\det A)^2$ with $\det A>0$, hence $\det A=1$ and $A=I$, contradiction. Thus $L_P(A)<0$ for all $A\neq I$, completing the proof of Theorem~\ref{th:expansion}. \qed

\begin{remark}[Unit isosceles right triangle]
For $P=\mathrm{conv}\{(0,0),(1,0),(0,1)\}$, one has $|P|=1/2$, $\Per(P)=2+\sqrt2$, and interior angles $\pi/2$, $\pi/4$, $\pi/4$, giving $U(P)=4C(2+\sqrt2)$ and $V(P)=8\corner(1)$.
\end{remark}

\section{Variational bounds, right-angle slope, and \texorpdfstring{$C^{1,1}_{\mathrm{loc}}$}{C1,1loc} regularity}\label{sec:regularity}

\subsection{Unbounded-wedge variational comparison}
To differentiate $\corner(k)$ with respect to $k$ without assuming differentiability of $m_k$, we use a simple variational sandwich that controls $\int_{W_k}\log(m_k/b)$ directly from the row residual of a trial function $b$.

\begin{lemma}[Variational sandwich on $W_k$]\label{lem:probe}
Fix $k\in\R$, let $T=T_{W_k,1}$, $a=m_k$, and let $b:W_k\to(0,\infty)$ be bounded, continuous, and such that $J:=\log a-\log b\in L^1(W_k)$. Set $d:=b-a$, $R:=b\,Tb-1$, $U_0:=d\,Tb$, and $V_0:=d\,Ta$. Then $d,R,U_0,V_0\in L^1(W_k)$,
\begin{equation}\label{eq:pairing}
  \int_{W_k} R = \int_{W_k} U_0 + \int_{W_k} V_0,
  \qquad
  \int_{W_k} U_0 - \int_{W_k} V_0 = \int_{W_k} d\,Td \ge 0.
\end{equation}
Furthermore, if $|R|\le 1/2$ pointwise on $W_k$ and $R^2\le Z$ for some $Z\in L^1(W_k)$, then
\begin{equation}\label{eq:probe-gain}
  0 \le 2\int_{W_k} J + \int_{W_k} R \le 4\int_{W_k} Z.
\end{equation}
\end{lemma}

\begin{proof}
Since $a$ and $b$ are positive and bounded above by some $M>0$, $M$-Lipschitz continuity of $\exp$ on $(-\infty,\log M]$ yields $|d|=|b-a|\le M|J|\in L^1(W_k)$. Because $Ta=1/a$ and $Tb$ are bounded, $U_0,V_0\in L^1(W_k)$. Writing $R=b\,Tb-a\,Ta = d\,Tb + a\,Td$, Fubini's theorem (justified because $d\in L^1(W_k)$, $a,b\in L^\infty(W_k)$, and $K_1$ is integrable in each variable) and symmetry of $K_1$ give $\int_{W_k} a\,Td = \int_{W_k} d\,Ta = \int_{W_k} V_0$ and $\int_{W_k}(U_0-V_0)=\int_{W_k} d\,Td\ge 0$ (by positive semidefiniteness of the Gaussian kernel $K_1$, via its positive Fourier transform).

Pointwise, using $a\,Ta=1$ and $\log s\le s-1$ for $s>0$,
\[
  J = -\log\frac{b}{a} \ge 1-\frac{b}{a} = -d\,Ta = -V_0,
\]
and using $b\,Tb=1+R$ and $a\,Tb = (1+R) - U_0$,
\[
  J = \log\frac{a\,Tb}{1+R} \le (a\,Tb - 1) - \log(1+R) = R - \log(1+R) - U_0.
\]
For $|R|\le 1/2$, elementary calculus gives $R-\log(1+R)\le 2R^2\le 2Z$. Integrating $J+V_0\ge 0$ and $J+U_0\le 2Z$ over $W_k$ and summing with~\eqref{eq:pairing} yields
\[
  -\int_{W_k} V_0 \le \int_{W_k} J \le 2\int_{W_k} Z - \int_{W_k} U_0.
\]
Since $\int_{W_k} V_0 \le \frac12\int_{W_k} R \le \int_{W_k} U_0$, multiplying by $2$ and adding $\int_{W_k} R$ gives~\eqref{eq:probe-gain}.
\end{proof}

\subsection{First-order expansion at the right angle}
Define the linear bijection $A_k:[0,\infty)^2\to W_k$ by $A_k(u,v):=(u,\,ku+D_k v)$, with Jacobian $\det A_k = D_k=\sqrt{1+k^2}$ and inverse $z\mapsto(d_1(z),d_2(z))$. Pulling back the Gaussian kernel $K_1$ by $A_k$ gives the displacement kernel
\begin{equation}\label{eq:Hk}
  H_k(r,s) := \frac{D_k}{\pi}\exp\!\Big(-(1+k^2)(r^2+s^2)-2k D_k r s\Big),
\end{equation}
whose marginals in $r$ and $s$ are both equal to $G$ (since $d_1,d_2$ are unit-normal projections). Extend $p$ by $0$ on $(-\infty,0)$ and set $f_u(r):=p(u)p(u-r)$, so $\int_\R G(r)f_u(r)\dd r = 1$ for every $u\ge 0$.

Choose the product trial $b(A_k(u,v)):=p(u)p(v)$. Since $H_k$ has marginals $G$ and $\int G f_u=\int G f_v=1$, its row residual centers cleanly as
\begin{equation}\label{eq:R-center}
  R(A_k(u,v)) = \int_{\R^2} H_k(r,s)\big(f_u(r)-1\big)\big(f_v(s)-1\big)\dd r\dd s.
\end{equation}
At $k=0$, $H_0(r,s)=G(r)G(s)$ factors, so the integral vanishes identically. Differentiating~\eqref{eq:Hk} at $k=0$ yields $\partial_k H_0(r,s)=-2rs\,G(r)G(s)$. Introduce the half-line flux
\begin{equation}\label{eq:flux}
  j(u) := p(u)\int_0^\infty 2(y-u)G(u-y)p(y)\dd y = -2\int_\R r G(r)\big(f_u(r)-1\big)\dd r.
\end{equation}
Differentiating the half-line equation~\eqref{eq:halfline} directly gives $j(u)=-\ell'(u)$ (equivalently, writing $j(u)=G(u)+\int_0^\infty 2(y-u)G(u-y)(p(u)p(y)-1)\dd y$, the second term has an antisymmetric $L^1([0,\infty)^2)$ integrand because $p$ is bounded and $p-1\in L^1$, so its integral vanishes). Using $p(0)=e^{1/2}$ from~\cite{DuanI} (or $\int_0^\infty G(u)\dd u = 1/2$), we obtain $\int_0^\infty j(u)\dd u = \ell(0) = 1/2$. We therefore compute the first-order term of~\eqref{eq:R-center}:
\[
  \int_{\R^2} \partial_k H_0(r,s)\big(f_u(r)-1\big)\big(f_v(s)-1\big)\dd r\dd s
  = -\frac12 j(u)j(v).
\]
Because $p(s)-1$ decays exponentially, we have $|f_u(r)-1|\le C_0 e^{-c_0 u + c_0|r|}$ for constants $C_0,c_0>0$. Combining this with a uniform second-order Taylor estimate on $H_k$ (e.g., for $|k|\le 1/12$, where the quadratic form in~\eqref{eq:Hk} has minimum eigenvalue $D_k(D_k-|k|)\ge 1/2$, absorbing polynomial and $e^{c_0(|r|+|s|)}$ factors into the Gaussian) yields constants $c,A_0>0$ such that for all $|k|\le 1/12$ and $u,v\ge 0$,
\[
  \left|R(A_k(u,v)) + \frac{k}{2}j(u)j(v)\right| \le A_0 k^2 e^{-c(u+v)},
  \qquad
  |R(A_k(u,v))| \le A_0 |k| e^{-c(u+v)}.
\]
Integrating over $W_k$ (Jacobian $D_k$) and using $\int_0^\infty j = 1/2$ gives
\[
  \int_{W_k} R = -\frac{k D_k}{8} + O(k^2) = -\frac{k}{8} + O(k^2).
\]
For sufficiently small $|k|$, $|R|\le 1/2$ uniformly and $R^2\le A_0^2 k^2 e^{-c(u+v)}$ has integral $O(k^2)$. Lemma~\ref{lem:probe} therefore gives
\[
  \int_{W_k} I_k(z)\dd z = \frac{k}{16} + O(k^2),
  \qquad
  \corner(k) = \left(\frac{1}{16} - 2C_1\right)k + O(k^2).
\]
Because $C_1>1/32$~\cite{DuanI}, we have $\corner'(0)=\frac{1}{16}-2C_1<0$. Changing variables to $\theta\in(0,\pi)$ via $F(\theta)=\corner(\cot\theta)$ and $\frac{\mathrm d}{\mathrm d\theta}\cot\theta|_{\pi/2}=-1$ yields $F'(\pi/2)=2C_1-\frac{1}{16}>0$, giving the right-angle slope and local sign statements of Theorem~\ref{th:angle}(b); strict monotonicity on a neighborhood of $\pi/2$ then follows immediately once we establish $F\in C^1(0,\pi)$ below.

\subsection{Differentiability and \texorpdfstring{$C^{1,1}_{\mathrm{loc}}$}{C1,1loc} regularity at arbitrary angles}
Let $O=[0,\infty)^2$, define $P_k(z):=I_k(A_k z)$ for $z\in O$ (extended by $0$ outside $O$), and set $N(k):=\int_O P_k(z)\dd z$, so that $\corner(k)=D_k N(k)-2k C_1$.

\begin{lemma}[Uniform decay on upper-bounded cotangents]\label{lem:common-decay}
For every $R_0\in\R$, there exist constants $M,c>0$ such that $|P_k(z)|\le M e^{-c\norm{z}}$ for all $k\le R_0$ and all $z\in O$.
\end{lemma}

\begin{proof}
Every wedge $W_k$ with $k\le R_0$ contains $W_{R_0}$, so translating a single interior ball of $W_{R_0}$ gives a uniform thickness constant $r>0$ and uniform scaling bounds $[e^{-B},e^B]$ across all $k\le R_0$. Applying Lemma~\ref{lem:locality}(b) to $W_k\subset H_1$ and $W_k\subset H_2$ bounds $|P_k(u,v)|$ by $D e^{-c_0\max(u,v)}$ with constants independent of $k\le R_0$, and $\norm{(u,v)}\le \sqrt2\max(u,v)$.
\end{proof}

To differentiate $N$ at an arbitrary $k\in\R$, fix a compact interval $[-R_0,R_0]$ and let $k,l\in[-R_0,R_0]$. Transplant $m_k$ onto $W_l$ in distance coordinates by defining $b(A_l z):=m_k(A_k z)$ for $z\in O$. Then $J(A_l z)=\log m_l(A_l z)-\log m_k(A_k z)=P_l(z)-P_k(z)$, so $\int_{W_l} J = D_l(N(l)-N(k))$. Expanding $b(A_l z)b(A_l(z-w))=p(u)p(v)p(u-r)p(v-s)e^{P_k(z)+P_k(z-w)}$ and using the marginal identities of $H_l$, the row residual of $b$ on $W_l$ takes the centered form
\[
  R(A_l z) = \int_{\R^2} H_l(w) L_k(z,w)\dd w,
\]
where $z=(u,v)$, $w=(r,s)$, and
\[
  L_k(z,w) := (f_u(r)-1)(f_v(s)-1) + f_u(r)f_v(s)\Big(e^{P_k(z)+P_k(z-w)}-1\Big).
\]
Because $m_k$ solves~\eqref{eq:wedge-eq} on $W_k$, this integral vanishes at $l=k$. Because the quadratic form in~\eqref{eq:Hk} has minimum eigenvalue $D_l(D_l-|l|)=(D_l+|l|)^{-1}D_l\ge 1/2$ for all $l\in\R$, absorbing the shift factors $e^{c_0(|r|+|s|)}$ and polynomial prefactors into the Gaussian and applying Lemma~\ref{lem:common-decay} shows that on $k,l\in[-R_0,R_0]$, the kernel $H_l$ and its first two $l$-derivatives multiplied by $L_k(z,w)$ are uniformly dominated by $M_1 e^{-c_1\norm{z}}e^{-\norm{w}^2/8}$. Setting $S_k(z):=\int_{\R^2}\partial_k H_k(w)L_k(z,w)\dd w$ and $g(k):=-\frac12\int_O S_k(z)\dd z$, Taylor's theorem gives
\[
  R(A_l z) = (l-k)S_k(z) + O\big((l-k)^2 e^{-c_1\norm{z}}\big)
\]
uniformly on $[-R_0,R_0]$. Applying Lemma~\ref{lem:probe} on $W_l$ and dividing by $D_l\ge 1$ yields uniform constants $M_2,\delta>0$ on $[-R_0,R_0]$ such that whenever $|l-k|<\delta$,
\begin{equation}\label{eq:N-tangent}
  |N(l) - N(k) - (l-k)g(k)| \le M_2 (l-k)^2.
\end{equation}
Letting $l\to k$ proves $N'(k)=g(k)$. Swapping $k$ and $l$ in~\eqref{eq:N-tangent} and adding gives $|(l-k)(g(l)-g(k))|\le 2M_2(l-k)^2$, hence $|g(l)-g(k)|\le 2M_2|l-k|$ for $|l-k|<\delta$. Thus $N\in C^{1,1}_{\mathrm{loc}}(\R)$, and
\[
  \corner'(k) = D_k' N(k) + D_k g(k) - 2C_1
\]
is locally Lipschitz on $\R$. Composing with $\theta\mapsto\cot\theta$ on $(0,\pi)$ gives $F\in C^1(0,\pi)$ with $F'(\theta)=-\corner'(\cot\theta)/\sin^2\theta$, proving Theorem~\ref{th:angle}(a). Together with $F'(\pi/2)>0$, continuity of $F'$ implies $F'>0$ on a neighborhood of $\pi/2$, completing Theorem~\ref{th:angle}(b).

\section{Non-cancellation on triangles, matrix stability, and prescription}\label{sec:stability}

\subsection{Two independent proofs of non-cancellation on triangles}
A basic question is whether the vertex sum $\sum_v F(\theta_v)$ could cancel identically on every triangle (as the angle defect $\sum(\theta_v-\pi/3)$ does). We present two independent refutations.

First, using only the right-angle derivative, set $k_0=1$ and $k_{n+1}:=k_n/(1+\sqrt{1+k_n^2})$, so $0<k_n\le 2^{-n}$. Writing $\theta_n\in(0,\pi/2)$ for the angle with $\cot\theta_n=k_n$, we have $\cot(\frac{\pi}{2}-\theta_n)=1/k_n$ and
\[
  \cot\!\left(\frac{\pi}{4}+\frac{\theta_n}{2}\right)
  = \frac{\cos\theta_n}{1+\sin\theta_n}
  = \frac{k_n}{1+\sqrt{1+k_n^2}} = k_{n+1}.
\]
Thus we can compare two sequences of genuine triangles: the right triangle with angles $(\frac{\pi}{2},\,\theta_n,\,\frac{\pi}{2}-\theta_n)$, whose corner sum is $\corner(k_n)+\corner(1/k_n)$ (since $\corner(0)=0$), and the isosceles triangle with angles $(\frac{\pi}{4}+\frac{\theta_n}{2},\,\frac{\pi}{4}+\frac{\theta_n}{2},\,\frac{\pi}{2}-\theta_n)$, whose corner sum is $2\corner(k_{n+1})+\corner(1/k_n)$. If both sequences vanished identically, then $n=0$ in the first sequence ($k_0=1$) gives $2\corner(1)=0$, i.e., $\corner(k_0)=0$, and subtracting the two sequences inductively gives $\corner(k_{n+1})=\frac12\corner(k_n)=0$ for all $n\ge 0$. Since $k_n\downarrow 0$, this contradicts $\corner'(0)=\frac{1}{16}-2C_1<0$.

Our second proof localizes non-cancellation to acute isosceles triangles with all three angles in $J:=(\pi/4,\pi/2)$ and establishes Theorem~\ref{th:stability}(a).

\begin{proof}[Proof of Theorem~\ref{th:stability}(a)]
For $\theta\in J=(\pi/4,\pi/2)$, the map $T(\theta):=(\pi-\theta)/2$ leaves $J$ invariant with $T^n(\theta)=\frac{\pi}{3}+(-1/2)^n(\theta-\frac{\pi}{3})$. Suppose for contradiction that $F(\theta)+2F(T(\theta))=0$ for all $\theta\in J$. Setting $\theta=\pi/3$ gives $F(\pi/3)=0$. For $\theta\in J\setminus\{\pi/3\}$, the ratio $F(\theta)/(\theta-\pi/3)$ is invariant under $T$:
\[
  \frac{F(\theta)}{\theta-\pi/3} = \frac{-2F(T(\theta))}{-2(T(\theta)-\pi/3)} = \frac{F(T^n(\theta))}{T^n(\theta)-\pi/3}
  \xrightarrow[n\to\infty]{} F'\!\left(\frac{\pi}{3}\right),
\]
using differentiability of $F$ at $\pi/3$ (Theorem~\ref{th:angle}(a)). Thus $F(\theta)=(\theta-\pi/3)F'(\pi/3)$ on $J$. Letting $\theta\uparrow\pi/2$ and using continuity with $F(\pi/2)=0$ forces $F'(\pi/3)=0$, hence $F\equiv 0$ on $J$, contradicting $F'(\pi/2)>0$.

Now consider the isosceles triangle $P_a=\mathrm{conv}\{(0,-a),(0,a),(1,0)\}$ for $a\in(\sqrt2-1,1)$. Its area is $|P_a|=a$, its perimeter is $2(a+\sqrt{1+a^2})$, its base angles $\beta$ satisfy $\cot\beta=a$ (so $\beta\in(\pi/4,3\pi/8)$), and its apex angle $\theta=\pi-2\beta\in(\pi/4,\pi/2)$ satisfies $\cot\theta=(1-a^2)/(2a)$. Hence all three angles of $P_a$ lie in $J$, and
\[
  U(P_a)=\frac{4C(a+\sqrt{1+a^2})}{a},
  \qquad
  V(P_a)=\frac{2}{a}\left(2\corner(a)+\corner\!\left(\frac{1-a^2}{2a}\right)\right).
\]
By the contradiction above, there exists $a_*\in(\sqrt2-1,1)$ with $V(P_{a_*})\neq 0$. By continuity of $a\mapsto V(P_a)$ and density of $\Q$, there exist rationals $p_0<q_0$ with $[p_0,q_0]\subset(\sqrt2-1,1)$, a rational $\eta>0$, and $\sigma\in\{-1,1\}$ such that $\sigma V(P_a)>\eta$ for all $a\in[p_0,q_0]$.

By homogeneity of degrees $-1$ and $-2$ for $\Per(tP)/|tP|$ and $|tP|^{-1}$, we have $U(tP+b)=U(P)/t$ and $V(tP+b)=V(P)/t^2$ for every $t>0$ and $b\in\R^2$. Substituting $A=tI$ ($R=\sqrt t\,I$) into~\eqref{eq:LB} yields
\[
  L_P(tI) = -\frac12\left(1-\frac{1}{\sqrt t}\right)^2 U(P),
  \qquad
  B_P(tI) = -\frac12\left(1-\frac{1}{t}\right)^2 V(P).
\]
Combining this with Theorem~\ref{th:expansion}(c) yields $-\sigma B_P(tI)>\frac{\eta}{2}(1-1/t)^2$ on $[p_0,q_0]$ for all $t>0$, $t\neq 1$, and all $b\in\R^2$.
\end{proof}

\subsection{Metric representation, regularity, and global coercivity}
For any $G\in\Sym$ (viewed as $G=R^2$ with $R\in\Sym$), define the metric edge lengths and angle cosines of $RP$ in terms of the edges $(l_i,v_i)$ and vertex edge-direction pairs $(a_i,b_i)$ of $P$:
\[
  d_G(v):=\sqrt{\inner{Gv}{v}}, \qquad m_G(v,w):=\frac{\inner{Gv}{w}}{d_G(v)d_G(w)}.
\]
Then $\det R=\sqrt{\det G}$, and
\begin{align*}
  \mathcal U(G)&:=\frac{2C}{|P|\sqrt{\det G}}\sum_i l_i d_G(v_i)=U(RP),\\
  \mathcal V(G)&:=\frac{2}{|P|\sqrt{\det G}}\sum_i F(\arccos m_G(a_i,b_i))=V(RP),
\end{align*}
so that on $\Sym$,
\begin{equation}\label{eq:LB-metric}
  L_P(A)=\mathcal U(A)-\tfrac12\mathcal U(I)-\tfrac12\mathcal U(A^2),
  \qquad
  B_P(A)=\mathcal V(A)-\tfrac12\mathcal V(I)-\tfrac12\mathcal V(A^2).
\end{equation}
Near any $G\in\Sym$, every square-root argument $\det G$ and $\inner{Gv}{v}$ is strictly positive, and linear independence of adjacent edges $(a_i,b_i)$ forces $m_G(a_i,b_i)\in(-1,1)$. Since $\corner\in C^{1,1}_{\mathrm{loc}}(\R)$ by Theorem~\ref{th:angle}(a), composing with $\cot\circ\arccos$ gives $F\circ\arccos\in C^{1,1}_{\mathrm{loc}}(-1,1)$. Thus $\mathcal U\in C^\infty(\Sym)$ and $\mathcal V\in C^{1,1}_{\mathrm{loc}}(\Sym)$, whence $L_P\in C^2(\Sym)$ and $B_P\in C^{1,1}_{\mathrm{loc}}(\Sym)$. Because the Fr\'echet derivative of $A\mapsto A^2$ at $I$ is $H\mapsto 2H$, differentiating~\eqref{eq:LB-metric} at $I$ yields $DL_P(I)=0$ and $DB_P(I)=0$. By the mean-value bound for $C^{1,1}$ maps on a small ball around $I$, there exist $r_P,K_P>0$ such that
\begin{equation}\label{eq:near-I}
  |L_P(A)| + |B_P(A)| \le K_P \opnorm{A-I}^2 \qquad (\opnorm{A-I}<r_P).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:stability}(b)]
Set $N:=A/\det A\in\Sym$. In dimension $2$, $\det N = 1/\det A$, so $N/\det N = A$ is an involution on $\Sym$. Writing $d=\det A^{1/2}$ so $\det A=d^2$, equation~\eqref{eq:L-explicit} becomes
\[
  -L_P(A) = \frac{C}{|P|}\sum_i L_i\,g(N,v_i),
  \qquad
  g(N,v) := 1 + \norm{Nv} - 2\sqrt{\inner{Nv}{v}}.
\]
For any unit vector $v$, set $x=\norm{Nv}$ and $y=\sqrt{\inner{Nv}{v}}$; then $y^2\le x$, $g=1+x-2y\ge 0$, and direct expansion gives the exact identity
\[
  2(1+x)g - \norm{(N-I)v}^2 = g^2 + 2(x-y^2) \ge 0.
\]
Hence $\norm{(N-I)v_i}^2 \le 2(1+\opnorm{N})g(N,v_i)$ for every edge $i$. Because two adjacent edge directions $v_i$ span $\R^2$, the continuous functional $D\mapsto \sum_i L_i\norm{Dv_i}^2$ is strictly positive on the compact unit sphere $\{\opnorm{D}=1\}$ of $2\times 2$ matrices, so there exists $c_0>0$ with $\sum_i L_i\norm{Dv_i}^2 \ge c_0\opnorm{D}^2$. Summing over $i$ yields
\begin{equation}\label{eq:N-coercive}
  c_1 \opnorm{N-I}^2 \le (1+\opnorm{N})\big(-L_P(A)\big) \qquad (c_1>0).
\end{equation}
To pass from $N$ back to $A=N/\det N$, choose $R\in(0,1]$ small enough that $M\mapsto M/\det M$ is $L_0$-Lipschitz on $B(I,R)$, and set $u:=\opnorm{N-I}$. If $u<R$, then $\opnorm{A-I}\le L_0 u$ and $1+\opnorm{N}\le 2+u\le 3$, so $(1+\opnorm{N})\min\{1,\opnorm{A-I}^2\}\le 3L_0^2 u^2$. If $u\ge R$, then $1+\opnorm{N}\le 2+u\le \frac{2+R}{R^2}u^2$. In either case,
\[
  (1+\opnorm{N})\min\{1,\opnorm{A-I}^2\} \le \left(3L_0^2+\frac{2+R}{R^2}\right)\opnorm{N-I}^2.
\]
Combining with~\eqref{eq:N-coercive} gives~\eqref{eq:coercive} with $c_P:=c_1/(3L_0^2+(2+R)/R^2)>0$. Finally, setting $\delta_P:=c_P\min\{1,r_P^2\}$, any $A\in\Sym$ with $-L_P(A)<\delta_P$ automatically satisfies $\opnorm{A-I}<r_P$, so~\eqref{eq:coercive} and~\eqref{eq:near-I} combine to give~\eqref{eq:local-stab}.
\end{proof}

\subsection{Three-scale recovery, eigendirection avoidance, and orbit dichotomy}
Fix $A\in\Sym$ and write $u_0=V(P)$, $v_0=V(A^{1/2}P)$, $w_0=V(AP)$. By homogeneity $V(tT)=V(T)/t^2$,
\begin{equation}\label{eq:ray-poly}
  B_P(tA) = \frac{v_0}{t} - \frac{u_0}{2} - \frac{w_0}{2t^2} \qquad (t>0).
\end{equation}
Setting $B_j:=B_P(A/j)=j v_0 - \frac12 u_0 - \frac12 j^2 w_0$ for $j=1,2,3$ and taking finite differences immediately yields the three-scale recovery identities~\eqref{eq:three-scale}:
\[
  B_1 - 2B_2 + B_3 = -w_0 = -V(AP), \qquad 3B_1 - 3B_2 + B_3 = -\tfrac12 u_0 = -\tfrac12 V(P).
\]
Notice also from~\eqref{eq:ray-poly} that if $V(P)\neq 0$, then on every ray $t\mapsto tA$ the polynomial $t^2 B_P(tA)$ is nonconstant and has at most two positive roots, so $\{A\in\Sym: B_P(A)\neq 0\}$ is relatively open and dense in $\Sym$.

\begin{proof}[Proof of Theorem~\ref{th:stability}(c)]
Suppose first that $B_P\equiv 0$ on $\Sym$. For any $D\in\GL$ and $b\in\R^2$, let $A=(D^\top D)^{1/2}\in\Sym$ be the polar factor, so $E=DA^{-1}\in O(2)$ is orthogonal. Rigid invariance of $V$ gives $V(DP+b)=V(EAP+b)=V(AP)=-(B_1-2B_2+B_3)=0$. Conversely, if $V$ vanishes on the entire affine orbit of $P$, then $B_P\equiv 0$ directly from~\eqref{eq:LB}.

Now suppose there exists $A\in\Sym$ with $\sigma V(AP)>\eta>0$ ($\sigma\in\{-1,1\}$). For $D\in\Sym$ and $t>0$,
\[
  -2t^2\sigma B_P(tD) = \sigma\big(\mathcal V(D^2)-2t\mathcal V(D)+t^2 V(P)\big).
\]
By continuity at $(D,t)=(A,0)$, there exists $r>0$ such that $-\sigma B_P(tD)>\eta/(2t^2)$ whenever $\opnorm{D-A}<r$ and $0<t<r$. Let $E\subset\R^2\setminus\{0\}$ be any countable set of forbidden directions, and let $J$ denote $90^\circ$ rotation. Choose $z=(1,s)$ such that $\inner{z}{x}\inner{z}{Jx}\neq 0$ for all $x\in E$ (each $x\in E$ forbids at most two slopes $s$). For $D_\lambda:=A+\lambda z z^\top$ ($\lambda>0$), we have $D_\lambda\in\Sym$ and
\[
  \inner{D_\lambda x}{Jx} = \inner{Ax}{Jx} + \lambda\inner{z}{x}\inner{z}{Jx},
\]
which vanishes for at most one $\lambda$ per $x\in E$. Choosing a sufficiently small $\lambda>0$ outside this countable forbidden set gives $D\in\Sym$ with $\opnorm{D-A}<r$ and $\inner{Dx}{Jx}\neq 0$ for all $x\in E$ (so no $x\in E$ is an eigenvector of $D$).

Given any $y>0$, choose $t\in(0,r)$ small enough that $\opnorm{tD}<1$ and $-\sigma B_P(tD)>y$. Along the segment $M_\theta:=(1-\theta)I+\theta tD$ ($\theta\in[0,1]$), we have $M_\theta\in\Sym$, $\opnorm{M_\theta}\le (1-\theta)+\theta\opnorm{tD}<1$ for all $\theta\in(0,1]$, and $\inner{M_\theta x}{Jx}=\theta t\inner{Dx}{Jx}\neq 0$ for all $x\in E$ and $\theta>0$. Since $B_P(M_0)=B_P(I)=0$ and $-\sigma B_P(M_1)>y$, the intermediate value theorem yields $\theta\in(0,1)$ with $B_P(M_\theta)=-\sigma y$.

To show that the set of non-homothetic contraction realizations avoiding any prescribed countable set $E_0\subset\R^2\setminus\{0\}$ is uncountable, suppose for contradiction it were countable; choosing one unit eigenvector $v_M$ for each matrix $M$ in that countable set and setting $E:=E_0\cup\{e_1\}\cup\{v_M\}$, the construction produces a new realization avoiding all of $E$, contradiction. Finally, for any nondegenerate triangle $P=\mathrm{conv}\{x,y,z\}$, there is an invertible affine map carrying $P$ to a fixed acute model $P_{a_*}$ from part~(a) (with fixed sign $\sigma$); polar decomposition yields $A\in\Sym$ with $V(AP)=V(P_{a_*})$ and hence the same universal sign $\tau:=-\sigma$ for every triangle.
\end{proof}

\section{Flat-angle limit, cosecant bound, and shape-ratio variation}\label{sec:flat}

\subsection{Nearest-wall subtraction and the flat-angle limit \texorpdfstring{$F(\pi^-)=0$}{F(pi-)=0}}
As $\theta\uparrow\pi$, we have $k=\cot\theta\to-\infty$, so $W_k$ opens toward the half-plane $H_1=\{x_1\ge 0\}$. In the definition $\corner(k)=\int_{W_k}I_k - 2kC_1$, both terms diverge separately as $k\to-\infty$. To isolate the exact cancellation, define the nearest-wall excess
\begin{equation}\label{eq:Jk}
  J_k(x):=\log m_k(x) - \ell(\min\{d_1(x),d_2(x)\}) \qquad (x\in W_k).
\end{equation}

\begin{proposition}[Flat-angle limit]\label{prop:flat}
One has $\lim_{k\to-\infty}\corner(k)=0$, equivalently $\lim_{\theta\uparrow\pi} F(\theta)=0$.
\end{proposition}

\begin{proof}
For every $k\le 0$ and $x\in W_k$, let $H_{\mathrm{near}}(x)\in\{H_1,H_2\}$ be the supporting half-plane achieving $\min\{d_1(x),d_2(x)\}$. Because the opening angle between the two bounding rays is $\theta\ge\pi/2$, the angle bisector separates $x$ from the excluded sector $H_{\mathrm{near}}(x)\setminus W_k$ by an angle of at least $\theta/2\ge\pi/4$; hence every point $y\in H_{\mathrm{near}}(x)\setminus W_k$ satisfies $\norm{x-y}\ge \norm{x}\sin(\pi/4)=\norm{x}/\sqrt2 > \norm{x}/2$. Since all $W_k$ with $k\le 0$ contain the first quadrant $W_0$, they share a uniform thickness constant and uniform scaling bounds $[e^{-B},e^B]$. Lemma~\ref{lem:locality}(b) therefore gives uniform constants $M,c>0$ independent of $k\le 0$ such that
\begin{equation}\label{eq:Jk-decay}
  |J_k(x)| \le M e^{-c\norm{x}} \qquad (k\le 0,\; x\in W_k).
\end{equation}

Next, fix any $x=(x_1,x_2)\in\R^2$ with $x_1>0$. Starting from $f_0(y):=\ell(y_1)$ on $W_k$, iterate $2n$ steps of the truncated Sinkhorn map $f\mapsto \operatorname{clip}_{[-B,B]}\big(\frac12(f-\log T_{W_k,1}e^f)\big)$. Because $W_k$ increases to the open right half-plane $\{x_1>0\}$ together with the vertical ray $\{x_1=0,\,x_2\ge 0\}$ (agreeing with $H_1$ up to a null set) and $e^B K_1(x,\cdot)$ is integrable, induction on $n$ and dominated convergence show that for each fixed $n$, the $2n$-th iterate converges pointwise at $x$ as $k\to-\infty$ to the $2n$-th iterate on $H_1$, which equals $\ell(x_1)$ identically. On the other hand, the uniform two-step contraction rate $q\in(0,1)$ for $k\le 0$ guarantees that the $2n$-th iterate differs from $\log m_k(x)$ by at most $2Bq^n$ uniformly for $k\le\min\{0,x_2/x_1\}$ (so $x\in W_k$). Choosing $n$ large and then $k\to-\infty$ yields $\log m_k(x)\to\ell(x_1)$. Since $d_2(x)=(x_2-kx_1)/D_k\to x_1$ as $k\to-\infty$, we obtain $J_k(x)\to 0$ for every $x$ with $x_1>0$. Extending $J_k$ by $0$ outside $W_k$, dominated convergence with the uniform majorant~\eqref{eq:Jk-decay} gives $\lim_{k\to-\infty}\int_{W_k} J_k(x)\dd x = 0$.

Finally, $J_k(x)-I_k(x)=\ell(\max\{d_1(x),d_2(x)\})$. Changing to distance coordinates $(u,v)=(d_1,d_2)$ (Jacobian $D_k$) and splitting $[0,\infty)^2$ along the diagonal $u=v$ gives
\[
  \int_{W_k} \ell(\max\{d_1(x),d_2(x)\})\dd x
  = D_k \int_{[0,\infty)^2} \ell(\max\{u,v\})\dd u\dd v
  = 2D_k\int_0^\infty u\ell(u)\dd u = 2D_k C_1.
\]
Hence
\begin{equation}\label{eq:corner-nearest}
  \corner(k) = \int_{W_k} J_k(x)\dd x - 2(D_k+k)C_1.
\end{equation}
Since $D_k+k = 1/(D_k-k)\to 0$ as $k\to-\infty$, taking $k\to-\infty$ in~\eqref{eq:corner-nearest} yields $\corner(k)\to 0$.
\end{proof}

\subsection{Non-constancy of the shape ratio on triangles}
The flat-angle limit yields a clean functional-equation proof that the shape ratio $\rho(P)=-V(P)/(2U(P)^2)$ is nonconstant on the affine orbit of any triangle.

\begin{proposition}[Shape ratio varies on isosceles triangles]\label{prop:ratio-varies}
For every $b\in\R$, there exists $a>0$ such that $\rho(P_a)\neq b$. Consequently, for every nondegenerate triangle $P\subset\R^2$, the shape ratio $\rho$ is nonconstant on the affine orbit of $P$.
\end{proposition}

\begin{proof}
Suppose for contradiction that $\rho(P_a)=b$ for all $a>0$. Substituting $U(P_a)=4C(a+D_a)/a$ and $V(P_a)=\frac{2}{a}(F(\theta)+2F(\beta))$, where $\beta=(\pi-\theta)/2\in(0,\pi/2)$ and $a=\cot\beta$, gives
\[
  F(\theta) + 2F(\beta) = d\,\frac{(a+D_a)^2}{a}, \qquad d := -16 C^2 b.
\]
Introduce $g(\theta):=D_{\cot\theta}+\cot\theta = \cot(\theta/2)$. Since $\cot\theta=(1-a^2)/(2a)$ and $D_{\cot\theta}=(1+a^2)/(2a)$, we have $g(\theta)=1/a$ and $g(\beta)=a+D_a$, whence the exact trigonometric identity
\[
  g(\theta) + 2g(\beta) = \frac{1}{a} + 2a + 2D_a = \frac{a^2 + (1+a^2) + 2aD_a}{a} = \frac{(a+D_a)^2}{a}.
\]
Thus $f(\theta):=F(\theta)-d\,g(\theta)$ satisfies $f(\theta)+2f((\pi-\theta)/2)=0$ for all $\theta\in(0,\pi)$, is differentiable at $\pi/3$, and satisfies $\lim_{\theta\uparrow\pi} f(\theta)=0$ (by Proposition~\ref{prop:flat} and $g(\pi^-)=0$). Repeating the iteration argument from Section~\ref{sec:stability} yields $f(\theta)=(\theta-\pi/3)f'(\pi/3)$ on $(\pi/4,\pi/2)$. Substituting this into the functional equation $f(\theta)=-2f((\pi-\theta)/2)$ twice extends $f(\theta)=(\theta-\pi/3)f'(\pi/3)$ first to $(0,\pi/2)$ and then to all of $(0,\pi)$. Letting $\theta\uparrow\pi$ forces $\frac{2\pi}{3}f'(\pi/3)=0$, so $f\equiv 0$ on $(0,\pi)$. Evaluating at $\theta=\pi/2$, where $F(\pi/2)=0$ and $g(\pi/2)=1$, yields $d=0$ and hence $F\equiv 0$ on $(0,\pi)$, contradicting $F'(\pi/2)>0$. Since every nondegenerate triangle is affinely equivalent to every $P_a$, $\rho$ cannot be constant on its affine orbit.
\end{proof}

\subsection{Global cosecant bound \texorpdfstring{$|F(\theta)|\le M/\sin\theta$}{|F(theta)|<=M/sin(theta)} and boundedness of \texorpdfstring{$\Sigma_P$}{SigmaP}}
When $k\to+\infty$ ($\theta\downarrow 0$), the thickness constant of $W_k$ degenerates to $0$, so the a priori scaling bounds of Lemma~\ref{lem:locality}(a) blow up. To control $|\corner(k)|$ uniformly for all $k\in\R$, we avoid any uniform bound on $m_k$ and work directly with the product trial $b(z)=p(d_1(z))p(d_2(z))$.

\begin{proposition}[Global cosecant bound]\label{prop:growth}
There exists $M>0$ such that $|\corner(k)|\le M\sqrt{1+k^2}$ for all $k\in\R$, equivalently $|F(\theta)|\le M/\sin\theta$ for all $\theta\in(0,\pi)$.
\end{proposition}

\begin{proof}
Set $a=m_k$, $b=p(d_1)p(d_2)$, $T=T_{W_k,1}$, $Q:=b\,Tb = 1+R$, $U_0=(b-a)Tb$, and $V_0=(b-a)Ta$. We first establish two $k$-independent pointwise bounds on $W_k$: there exist $A,c,\delta>0$ independent of $k\in\R$ such that
\begin{equation}\label{eq:unif-row}
  |R(x)| \le A e^{-c(d_1(x)+d_2(x))},
  \qquad
  Q(x) \ge \delta \min\{1,d_1(x)\}^2 \quad (d_1(x)>0).
\end{equation}
The first inequality follows from~\eqref{eq:R-center} transformed back to Euclidean displacement $w\in\R^2$: because the two inward normals $n_1,n_2$ are unit vectors, $|\inner{n_j}{w}|\le \norm{w}$, so $|f_u(r)-1|\le C_0 e^{-c_0 u + c_0\norm{w}}$ and $|f_v(s)-1|\le C_0 e^{-c_0 v + c_0\norm{w}}$ integrate against $K_1(w)$ with constants independent of $k$. For the second inequality, if $x\in W_k$ has $d_1(x)>0$, moving from $x$ by $r:=\frac12\min\{1,d_1(x)\}$ in the direction $n_2$ places an open ball of radius $r$ entirely inside $W_k\cap B(x,1)$ (because $d_2$ increases by $r$ while $d_1$ decreases by at most $r\le d_1(x)/2$); its area $\pi r^2$ together with $\inf p > 0$ yields the lower bound on $Q(x)$.

Next, as in Lemma~\ref{lem:probe}, $I_k+V_0\ge 0$ and $I_k+U_0\le Q-1-\log Q$ on $W_k$. If $Q\ge 1$, then $Q-1-\log Q\le Q-1=|R|$; if $1/2\le Q<1$, then $-\log Q\le Q^{-1}-1$ gives $Q-1-\log Q\le (1-Q)^2/Q\le 2|R|$. If $Q<1/2$, then $|R|=1-Q>1/2$, and using~\eqref{eq:unif-row} gives
\[
  Q-1-\log Q \le -\log Q \le |\log\delta| + 2|\log\min\{1,d_1\}| \le 2\big(|\log\delta|+4 d_1^{-1/2}\big)|R|.
\]
Combining both cases yields
\[
  Q-1-\log Q \le \big(3+2|\log\delta|+8 d_1^{-1/2}\big)|R| \qquad (d_1>0).
\]
Set $Z(x):=A(3+2|\log\delta|+8 d_1(x)^{-1/2})e^{-c(d_1(x)+d_2(x))}$. In distance coordinates $(u,v)$,
\[
  \int_{W_k} u^{-1/2}e^{-c(u+v)}\dd z = D_k\left(\int_0^\infty u^{-1/2}e^{-cu}\dd u\right)\left(\int_0^\infty e^{-cv}\dd v\right) = D_k\Gamma(1/2)c^{-3/2},
\]
so $\int_{W_k} Z\le M_1 D_k$ and $\int_{W_k}|R|\le (A/c^2)D_k$. Using the pairing~\eqref{eq:pairing} (on $W_k\setminus\{d_1=0\}$, since $\{d_1=0\}$ has measure zero), we obtain
\[
  0 \le 2\int_{W_k} I_k + \int_{W_k} R \le 2\int_{W_k} Z,
\]
whence $\left|\int_{W_k} I_k\right|\le M_2 D_k$. Adding $|2k C_1|\le 2|C_1|D_k$ proves $|\corner(k)|\le (M_2+2|C_1|)D_k$.
\end{proof}

Proposition~\ref{prop:growth} immediately implies uniform boundedness of the affine shape spectrum $\Sigma_P$ for every polygon $P$: at vertex $i$ of $P$ with emanating edge vectors $v_i,w_i$, the image $T=DP+b$ ($D\in\GL$) has area $|T|=|\det D|\,|P|$ and vertex sine $\sin\theta_i(T)=\frac{|\det(Dv_i,Dw_i)|}{\norm{Dv_i}\norm{Dw_i}}=\frac{|\det D|\,|\det(v_i,w_i)|}{\norm{Dv_i}\norm{Dw_i}}$, so
\begin{equation}\label{eq:area-sine}
  \frac{|T|}{\sin\theta_i(T)} = \frac{|P|\,\norm{Dv_i}\norm{Dw_i}}{|\det(v_i,w_i)|}
  \le \frac{|P|}{|\det(v_i,w_i)|}\,\Per(T)^2.
\end{equation}
Since $|\rho(T)|=\frac{|T|\,|\sum_i F(\theta_i(T))|}{4C^2\Per(T)^2}$, applying Proposition~\ref{prop:growth} and summing~\eqref{eq:area-sine} over $i$ yields a finite bound $H_P>0$ such that $|\rho(DP+b)|\le H_P$ for all $D\in\GL$ and $b\in\R^2$.

\section{Joint realizability, quartic dichotomy, and the universal triangle window}\label{sec:window}

\subsection{Parameterizing the fixed-leading-term level set}
Fix a compact convex polygon $P$ and let $A\in\Sym$. Write $u:=U(P)>0$, $v:=U(A^{1/2}P)>0$, and $w:=U(AP)>0$. For any positive scale $x>0$, homogeneity gives
\begin{equation}\label{eq:scaled-pair}
  L_P(x^{-2}A) = vx - \frac{u}{2} - \frac{w x^2}{2},
  \qquad
  B_P(x^{-2}A) = V(A^{1/2}P)x^2 - \frac{V(P)}{2} - \frac{V(AP)}{2}x^4.
\end{equation}
Evaluating $L_P(x^{-2}A)\le 0$ at $x=v/w$ yields $v^2\le uw$, with strict inequality whenever $A$ is non-homothetic (since then $x^{-2}A\neq I$ for all $x>0$). Define $d_A:=v/\sqrt w$ (so $d_A<d_I=\sqrt u$ for non-homothetic $A$), and for $r>0$ let
\[
  z_A(r):=\frac{vr+\sqrt{v^2r^2+w}}{w},
  \qquad
  M_A(r):=\frac{r^2}{z_A(r)^2}A.
\]
Since $w z_A(r)^2 = 1 + 2vr z_A(r)$, setting $x=z_A(r)/r$ in~\eqref{eq:scaled-pair} gives
\begin{equation}\label{eq:level-spec}
  L_P(M_A(r)) = -\frac{u}{2} - \frac{1}{2r^2},
  \qquad
  r^4 B_P(M_A(r)) = H_A(r),
\end{equation}
where
\[
  H_A(r) := V(A^{1/2}P)r^2 z_A(r)^2 - \frac{V(P)}{2}r^4 + \rho(AP)\big(1+2vr z_A(r)\big)^2.
\]
The function $H_A$ extends smoothly to $r=0$ with $z_A(0)=w^{-1/2}$, yielding
\begin{equation}\label{eq:HA-deriv}
  H_A(0) = \rho(AP), \qquad H_A'(0) = 4\rho(AP)d_A.
\end{equation}

\subsection{Uniform per-matrix ratio estimate and sharp ray lower bound}
\begin{proof}[Proof of Theorem~\ref{th:window}(a)]
Let $A\in\Sym$ satisfy $L:=L_P(A)\le -1$, and set $s:=\sqrt{-L}\ge 1$. From $L=v-u/2-w/2=-s^2$ we have $w=2s^2+2v-u$. Combining with $v^2\le uw$ gives $(v-u)^2\le 2u s^2$, so $v\le u+\sqrt{2u}\,s\le (2u+1)s$ (using $s\ge 1$ and $\sqrt{2u}\le u+1$). Setting $e:=w-2s^2=2v-u$ gives $|e|\le (5u+2)s$. Writing $a=\rho(AP)$, $b=\rho(A^{1/2}P)$, $d=\rho(P)$, and substituting $V(T)=-2\rho(T)U(T)^2$ into $B_P(A)=V(A^{1/2}P)-\frac12 V(P)-\frac12 V(AP)$ yields the exact identity
\[
  B_P(A) - 4a L^2 = a(4s^2 e + e^2) - 2b v^2 + d u^2.
\]
Because $|a|,|b|,|d|\le H_P$ by Section~\ref{sec:flat}, dividing by $s^4=L^2$ and using $s\ge 1$ yields~\eqref{eq:uniform-ratio} with
\[
  K_P := H_P\big(4(5u+2) + (5u+2)^2 + 2(2u+1)^2 + u^2\big).
\]
Conversely, suppose $x\in\Sigma_P\setminus\{0\}$. By polar decomposition, choose $A\in\Sym$ with $4\rho(AP)=x\neq 0$. Along the ray $M_A(r)$ ($r>0$), we have $L=-(u+r^{-2})/2$ and
\[
  G_A(r) := \frac{B_P(M_A(r))}{L_P(M_A(r))^2} = \frac{4 H_A(r)}{(1+u r^2)^2}.
\]
By~\eqref{eq:HA-deriv}, $G_A(0)=4\rho(AP)=x$ and $G_A'(0)=16\rho(AP)d_A = 4x d_A\neq 0$. Hence there exists $c_0>0$ such that $|G_A(r)-x|>c_0 r$ for all sufficiently small $r>0$. Since $2r\sqrt{-L}=\sqrt{2+2ur^2}\ge 1$, this gives $|G_A(r)-x|> (c_0/2)/\sqrt{-L}$, proving sharpness of the $1/\sqrt{-L}$ rate along rays.
\end{proof}

\subsection{Limit window, continuum realizations, and quartic dichotomy}
\begin{proof}[Proof of Theorem~\ref{th:window}(b) and~(c)]
Fix $L<-u/2$ and let $r:=1/\sqrt{-2L-u}>0$. If $A\in\Sym$ satisfies $L_P(A)=L$, then $z_A(r)=r$ and hence $M_A(r)=A$; conversely every $A\in\Sym$ satisfies $L_P(M_A(r))=L$. Therefore the normalized fiber $E_L:=\mathcal B_P(L)/L^2$ equals $\{G_A(r):A\in\Sym\}$, which is the continuous image of the convex cone $\Sym$ and hence a nonempty interval.

For $L\le\min\{-1,-u/2-1\}$, set $\delta_L:=K_P/\sqrt{-L}$. By~\eqref{eq:uniform-ratio}, every $y=B_P(A)/L^2\in E_L$ lies within $\delta_L$ of $4\rho(AP)\in\Sigma_P$, so $E_L\subset[\alpha_P-\delta_L,\beta_P+\delta_L]$. Conversely, every $x\in\Sigma_P$ has the form $4\rho(AP)$ for some $A\in\Sym$ (by polar decomposition), and $G_A(r)\in E_L$ satisfies $|G_A(r)-x|\le\delta_L$ because $\rho(M_A(r)P)=\rho(AP)$; thus $\Sigma_P\subset[\inf E_L-\delta_L,\sup E_L+\delta_L]$. Consequently $E_L$ is bounded, and both $|\inf E_L-\alpha_P|$ and $|\sup E_L-\beta_P|$ are at most $\delta_L$. Multiplying by $L^2>0$ yields~\eqref{eq:window-bounds}.

Next, let $[p,q]\subset(\alpha_P,\beta_P)$ be nonempty ($p\le q$). Choose $A,D\in\Sym$ with $4\rho(AP)<p\le q<4\rho(DP)$. Using small perturbations inside $\Sym$ preserving these strict inequalities, we may arrange $\inner{A e_1}{J e_1}\neq 0$ and then, picking a unit eigenvector $v$ of $A$, arrange $\inner{D v}{J v}\neq 0$. Consider the shifted segment $N(h,t):=(1-t)A+tD+hI$ for $t\in[0,1]$ and small $h\in(0,h_0]$. For $r\in(0,r_0]$ and $h\in(0,h_0]$ sufficiently small, $G_{N(h,0)}(r)<p\le q<G_{N(h,1)}(r)$. For any fixed $L\ll -1$ (so $r=1/\sqrt{-2L-u}\le r_0$), any $y\in[p,q]$, and each $h\in(0,h_0]$, the intermediate value theorem produces $t(h)\in(0,1)$ with $G_{N(h,t(h))}(r)=y$, giving $M(h):=M_{N(h,t(h))}(r)$ with $L_P(M(h))=L$ and $B_P(M(h))=yL^2$. Writing $M(h)=c N(h,t)$ ($c>0$), the invariants $T_v(M):=\inner{Mv}{Jv}=ct\inner{Dv}{Jv}$ and $T_{e_1}(M)$ uniquely recover $ct$, then $c(1-t)$, hence $c,t$, and finally $h$ from $M/c-(1-t)A-tD=hI$ (and also force $M(h)$ to be non-homothetic). Composing with an injection $\R\hookrightarrow(0,h_0]$ yields a continuum of realizations. Furthermore,
\[
  (-L)M_{N(h,t)}(r) = \frac{1+ur^2}{2 z_{N(h,t)}(r)^2} N(h,t)
\]
extends continuously to $(r,h,t)\in[0,r_0]\times[0,h_0]\times[0,1]$, so its image is a compact set $\mathcal K\subset\Sym$ containing no homotheties; for $L\ll -1$, $\opnorm{M(h)}\le (-L)^{-1}\sup_{\mathcal K}\opnorm{\cdot}<1$.

For the quartic-versus-cubic width dichotomy, note that with $L(s)=-(u+s^2)/2$, we have $r=1/s$ and $s^4=4L^2/(1+u/s^2)^2$. If $\rho$ is nonconstant on the affine orbit of $P$, pick $A\in\Sym$ with $H_A(0)=\rho(AP)\neq\rho(P)=H_I(0)$. Any closed subinterval $[p',q']$ strictly between $H_A(0)$ and $H_I(0)$ lies strictly between $H_D(r)$ and $H_I(r)$ for all small $r>0$ and all $D$ close to $A$. Applying the rank-one perturbation of Section~\ref{sec:stability} along $D_t=(1-t)I+tD$ realizes $s^4[p',q']$ via uncountably many eigendirection-avoiding strict contractions. Conversely, if $\rho\equiv a$ on the affine orbit of $P$, then any $A\in\Sym$ with $L_P(A)=-(u+s^2)/2$ ($s\ge 1$) satisfies $w=s^2+2v$, $(v-u)^2\le u s^2+u^2$, $v\le(2u+1)s$, and the exact identity
\[
  B_P(A) - a s^4 = a(4v s^2 + 2v^2 + u^2),
\]
giving $|B_P(A)-a s^4|\le K'_P s^3$, which precludes any quartic interval $s^4[p',q']$ with $p'<q'$ as $s\to\infty$.

Finally, for part~(c), any two nondegenerate triangles are affinely equivalent, so $\Sigma_P$ is the \emph{same} bounded set for every triangle $P$. Proposition~\ref{prop:ratio-varies} proves that $\Sigma_P$ contains at least two distinct points, so $\alpha:=\inf\Sigma_P<\beta:=\sup\Sigma_P$ are universal constants; choosing rationals $p<q$ inside $(\alpha,\beta)\setminus\{0\}$ yields the universal rational band. To obtain the universal cubic band, fix one acute model $P_{a_*}$ with $a:=\rho(P_{a_*})\neq 0$ and pull it back to any triangle $P$ via polar decomposition to get $A\in\Sym$ with $H_A(0)=a$. We construct a two-endpoint bracket around $a+tr$ for small $r=1/s>0$ via a case split: if $\rho(P)\neq a$, then $H_A(0)=a\neq H_I(0)$, so choosing a closed interval $[p_P,q_P]$ strictly on the side of $H_A'(0)$ toward $H_I(0)$ traps $a+tr$ strictly between $H_A(r)$ and $H_I(r)$ for all small $r>0$; if instead $\rho(P)=a$, pick any non-homothetic $D_0\in\Sym$, for which either $\rho(D_0 P)\neq a$ (again giving zeroth-order separation $H_{D_0}(0)\neq H_I(0)=a$) or $\rho(D_0 P)=a$ (where $H_{D_0}(0)=H_I(0)=a$ while $H_{D_0}'(0)=4a d_{D_0}\neq 4a d_I=H_I'(0)$, so any closed subinterval $[p_P,q_P]$ strictly between $4a d_{D_0}$ and $4a d_I$ traps $a+tr$ strictly between $H_{D_0}(r)$ and $H_I(r)$ for all small $r>0$). In every case, letting $A_1\in\{A,D_0\}$ be the non-identity endpoint, compactness and joint continuity on $D_t=(1-t)I+tD$ ($t\in[0,1]$) ensure $r^2 U(D_t P)\opnorm{D_t}<1$—hence $\opnorm{M_{D_t}(r)}<1$ since $w z^2\ge 1$—for all small $r>0$ and all $D\in\Sym$ sufficiently close to $A_1$. Applying the rank-one eigendirection-avoiding perturbation of Section~\ref{sec:stability} to $A_1$ preserves the strict endpoint inequalities around $a+tr$, and the intermediate value theorem along $t\mapsto H_{D_t}(r)$ realizes $(L,B)=(-(u+s^2)/2,\,as^4+ts^3)$ via uncountably many eigendirection-avoiding strict contractions. Since $(L,B)\mapsto (s,t)=(\sqrt{-2L-u},(B-as^4)/s^3)$ is a local homeomorphism on $\{s>s_0,\,p_P<t<q_P\}$ and $|B|=s^3|as+t|\to\infty$ as $s\to\infty$, the joint range contains open balls at arbitrarily large $(-L,|B|)$.
\end{proof}

\section{Small-angle asymptotics, 1D integral formula, and certified strict sign}\label{sec:thin}

We now prove Theorem~\ref{th:angle}(d). Recall $D_k=\sqrt{1+k^2}$, $N_k:=D_k^{-1}\int_{W_k}I_k(z)\dd z$, and $\corner(k)=D_k N_k - 2k C_1$. Because $D_k/k\to 1$ as $k\to+\infty$ and $\theta\cot\theta\to 1$ as $\theta\downarrow 0$, proving~\eqref{eq:small-angle} is equivalent to proving that $\lim_{k\to+\infty} N_k = M$ exists, that $M - 2C_1 = \int_0^\infty[\int_0^d\log p_d(s)\dd s - 2C]\dd d$, and that $M < 2C_1 - 1/100$.

\subsection{Dimensional reduction in distance coordinates}
Work in the first quadrant $Q:=[0,\infty)^2$ with coordinates $z=(s,t)=(d_1,d_2)$, so $A_k^{-1}$ has Jacobian $D_k^{-1}$. Define the trial class $\mathcal G$ to consist of all continuous functions $g:Q\to\R$ satisfying an exponential bound $|g(s,t)|\le A e^{-c(s+t)}$ for some $A,c>0$. For $g\in\mathcal G$, set $b_g(s,t):=p(s)p(t)e^{g(s,t)}$ on $Q$ and $b_g:=0$ outside $Q$. Pulling back the row product on $W_k$ via $A_k$ and changing integration variables to the Euclidean displacement $(u,v)\in\R^2$ gives
\[
  R_{k,g}(z) = b_g(z)\int_{\R^2}\pi^{-1}e^{-u^2-v^2} b_g\!\left(z - \left(u,\frac{v-ku}{D_k}\right)\right)\dd u\dd v.
\]
As $k\to+\infty$, $(u,(v-ku)/D_k)\to (u,-u)$. For fixed $z=(s,t)\in Q$, the limiting shifted point $(s-u,t+u)$ hits the boundary $\partial Q$ only at $u=s$ or $u=-t$ (a set of measure zero in $\R^2$). Integrating out $v$ leaves the one-dimensional Gaussian kernel $G(u)=\pi^{-1/2}e^{-u^2}$, so dominated convergence yields the continuous slicewise limit
\begin{equation}\label{eq:Rg}
  R_{k,g}(s,t) \xrightarrow[k\to+\infty]{} R_g(s,t) := b_g(s,t)\int_0^{s+t} G(s-y) b_g(y,\,s+t-y)\dd y.
\end{equation}
Notice that $R_g$ completely decouples across diagonal slices of constant width $d:=s+t\ge 0$.

Adapting the uniform estimates~\eqref{eq:unif-row} to a fixed $g\in\mathcal G$ (absorbing $e^{g(z)+g(z-w)}-1$ into the Gaussian decay by $\exp(2c^2+\norm{w}^2/2)$ and multiplying the lower bound by $e^{-2\norm{g}_\infty}$), there exist constants $A',c',\delta>0$ depending on $g$ (but independent of $k\in\R$) such that
\[
  |R_{k,g}(s,t)-1|\le A' e^{-c'(s+t)}, \qquad R_{k,g}(s,t)\ge \delta\min\{1,s\}^2 \quad (s>0).
\]
Let $D(r):=r-1-\log r\ge 0$ for $r>0$ (assigning an arbitrary finite value at the single null point $(0,0)$ where $R_g(0,0)=0$). Exactly as in Section~\ref{sec:flat}, $D(R_{k,g}(s,t))$ is uniformly dominated by a constant multiple of $(1+s^{-1/2})e^{-c'(s+t)}\in L^1(Q)$. Defining the trial functionals
\[
  J_k(g):=\int_Q g - \frac12\int_Q (R_{k,g}-1),
  \qquad
  J(g):=\int_Q g - \frac12\int_Q (R_g-1),
\]
dominated convergence yields
\begin{equation}\label{eq:Jk-lim}
  \lim_{k\to+\infty} J_k(g) = J(g), \qquad \lim_{k\to+\infty}\int_Q D(R_{k,g}) = \int_Q D(R_g)
\end{equation}
for every $g\in\mathcal G$.

\subsection{Variational limit \texorpdfstring{$N_k\to\sup_{\mathcal G} J(g)$}{Nk -> sup J(g)}}
Set $M:=\sup_{g\in\mathcal G} J(g)$ (note $0\in\mathcal G$). Repeating the pairing of Lemma~\ref{lem:probe} with $I_k-g$ in place of $I_k$ (without assuming $|R_{k,g}-1|\le 1/2$, keeping the exact Bregman remainder $D(R_{k,g})$) gives, for every $g\in\mathcal G$ and every $k\in\R$,
\begin{equation}\label{eq:thin-sandwich}
  J_k(g) \le N_k \le J_k(g) + \int_Q D(R_{k,g}).
\end{equation}
By Proposition~\ref{prop:growth}, $N_k$ is bounded above, so $M<\infty$.

\begin{lemma}[Variational gap estimate]\label{lem:gap}
For every $g\in\mathcal G$, one has $\int_Q D(R_g) \le 2\big(M - J(g)\big)$. Consequently, $\lim_{k\to+\infty} N_k = M$ and $\lim_{k\to+\infty}\corner(k)/k = M - 2C_1$.
\end{lemma}

\begin{proof}
For any $f,g\in\mathcal G$, the difference $e^{f(z)+f(w)}-1$ is bounded by a constant multiple of $|f(z)|+|f(w)|$ (since $f$ is bounded), which integrates against the symmetric kernel $K_1$ and bounded factors $b_g$; applying the elementary inequality $2e^{f(z)+f(w)}\le e^{2f(z)}+e^{2f(w)}$ inside the symmetric kernel integral for $R_{k,g+f}-R_{k,g}$ and letting $k\to+\infty$ yields
\[
  \int_Q \big[2f - R_g(e^{2f}-1)\big] \le 2\big(J(g+f)-J(g)\big) \le 2\big(M - J(g)\big).
\]
For each $\eta\in(0,1]$, define the truncated logarithmic update $f_\eta:=-\frac12\log\max\{\eta,R_g\}$. Because $R_g$ is continuous on $Q$, $|\max\{\eta,R_g\}-1|\le |R_g-1|\le A'e^{-c'(s+t)}$, and $\log$ is Lipschitz on $[\eta,\infty)$, we have $f_\eta\in\mathcal G$. For every $r>0$, setting $u=-\frac12\log\max\{\eta,r\}$, direct checking shows
\[
  0 \le 2u - r(e^{2u}-1) \le D(r),
  \qquad\text{and}\qquad
  r\ge\eta \implies 2u - r(e^{2u}-1) = D(r).
\]
Since $R_g>0$ almost everywhere on $Q$ and $D(R_g)\in L^1(Q)$, letting $\eta\downarrow 0$ via dominated convergence yields $\int_Q D(R_g)\le 2(M-J(g))$.

Now let $a<M<b$, and choose $g\in\mathcal G$ with $J(g)>\max\{a,\,2M-b\}$, so $J(g)+\int_Q D(R_g)\le 2M-J(g)<b$. Passing to the limit $k\to+\infty$ in~\eqref{eq:thin-sandwich} via~\eqref{eq:Jk-lim} shows $a<\liminf_{k\to+\infty} N_k \le \limsup_{k\to+\infty} N_k < b$. Thus $N_k\to M$.
\end{proof}

Notice that Lemma~\ref{lem:gap} requires neither uniform bounds on $m_k$ as $k\to+\infty$ nor attainment of the supremum $M$ inside $\mathcal G$.

\subsection{Identification of \texorpdfstring{$M-2C_1$}{M-2C1} as a 1D interval-scaling integral}
For each $d>0$, $[0,d]$ is compact with strictly positive continuous Gaussian kernel $G(s-t)$ and positive Lebesgue measure $d$, so compact Sinkhorn scaling (as in~\cite{DuanI}) yields a unique positive continuous solution $p_d\in C([0,d],(0,\infty))$ of~\eqref{eq:interval-eq}. Define
\[
  H(d):=\int_0^d \log p_d(s)\dd s - 2\int_0^d \ell(s)\dd s,
\]
and for $g\in\mathcal G$, let $J_d(g):=\int_0^d [g(s,d-s)-\frac12(R_g(s,d-s)-1)]\dd s$ and $E_d(g):=\int_0^d D(R_g(s,d-s))\dd s$.

Applying the 1D interval pairing on $[0,d]$ between the exact solution $p_d$ and the slice trial $s\mapsto b_g(s,d-s)=p(s)p(d-s)e^{g(s,d-s)}$, and using the reflection symmetry $\int_0^d \ell(d-s)\dd s=\int_0^d\ell(s)\dd s$, gives
\begin{equation}\label{eq:slice-bounds}
  0 \le H(d) - J_d(g) \le E_d(g) \qquad (d>0,\; g\in\mathcal G).
\end{equation}
Since $(d,s)\mapsto(s,d-s)$ preserves Lebesgue measure on $\{0\le s\le d\}$, Fubini's theorem gives $\int_0^\infty J_d(g)\dd d = J(g)$ and $\int_0^\infty E_d(g)\dd d = \int_Q D(R_g)$.

To prove measurability and integrability of $H$ without assuming joint measurability of $(d,s)\mapsto p_d(s)$, choose a sequence $g_n\in\mathcal G$ with $M-J(g_n)<2^{-n}$. By Lemma~\ref{lem:gap}, $\int_0^\infty E_d(g_n)\dd d \le 2^{1-n}$, so along a subsequence $E_d(g_{n_j})\to 0$ for almost every $d>0$. By~\eqref{eq:slice-bounds}, the measurable functions $d\mapsto J_d(g_{n_j})$ converge almost everywhere to $H(d)$, so $H$ is Lebesgue measurable. Comparing against $g=0$ in~\eqref{eq:slice-bounds} dominates $|H(d)|$ by $|J_d(0)|+E_d(0)\in L^1([0,\infty))$, so $H\in L^1([0,\infty))$. Integrating~\eqref{eq:slice-bounds} over $d\in[0,\infty)$ yields
\[
  J(g) \le \int_0^\infty H(d)\dd d \le J(g)+\int_Q D(R_g) \le 2M - J(g)
\]
for every $g\in\mathcal G$, forcing $\int_0^\infty H(d)\dd d = M$.

Finally, let $T_\ell(d):=\int_d^\infty \ell(s)\dd s$. Since $\int_0^\infty s|\ell(s)|\dd s<\infty$, Tonelli/Fubini on $\{0\le d\le s\}$ gives $T_\ell\in L^1([0,\infty))$ and $\int_0^\infty T_\ell(d)\dd d = \int_0^\infty s\ell(s)\dd s = C_1$. Because $\int_0^d\ell(s)\dd s = C - T_\ell(d)$, we have
\[
  \int_0^d \log p_d(s)\dd s - 2C = H(d) - 2T_\ell(d) \in L^1([0,\infty)),
\]
and integrating over $d\in[0,\infty)$ yields
\[
  \lambda := M - 2C_1 = \int_0^\infty\left[\int_0^d \log p_d(s)\dd s - 2C\right]\dd d.
\]
Because $p_d$ is the unique positive continuous solution on $[0,d]$, the formula is independent of how any positive continuous representative family $\{p_d\}_{d>0}$ is defined outside $[0,d]$ (or at the null point $d=0$).

\subsection{Whole-line Gaussian energy comparison and certified strict sign \texorpdfstring{$\lambda<-1/100$}{lambda<-1/100}}
To prove $\lambda<-1/100$, we obtain a trial-independent upper bound on $M=\sup_{\mathcal G} J(g)$ by comparing each slice trial against a whole-line superposition of two half-line profiles. Set
\[
  v(s):=p(s)-1, \qquad w(s):=\frac{v(s)^2}{p(s)}, \qquad P(s):=\mathbf 1_{\{s\ge 0\}} p(s),
\]
and let $B f(s):=\int_\R G(s-y)f(y)\dd y$ denote whole-line Gaussian convolution. For fixed $g\in\mathcal G$ and $d>0$, define two integrable functions on $\R$:
\begin{align*}
  a(s)&:=\mathbf 1_{[0,d]}(s)b_g(s,d-s),\\
  b(s)&:=P(s)+P(d-s)-1 = \mathbf 1_{[0,d]}(s) + \mathbf 1_{\{s\ge 0\}}v(s) + \mathbf 1_{\{s\le d\}}v(d-s).
\end{align*}
By positive semidefiniteness of the whole-line Gaussian kernel $G$,
\begin{equation}\label{eq:full-energy}
  0 \le \int_\R (a-b)B(a-b) = \int_\R (aBa - 2aBb + bBb).
\end{equation}
On $[0,d]$, $a(s)Ba(s) = R_g(s,d-s)$, so adding~\eqref{eq:full-energy} to $2J_d(g)=\int_0^d (2g(s,d-s)+1-R_g(s,d-s))\dd s$ eliminates the nonlinear term $-R_g$ completely:
\begin{equation}\label{eq:2Jd-bound}
  2J_d(g) \le \int_0^d \big(2g(s,d-s)+1-2aBb+bBb\big)\dd s + \int_{-\infty}^0 bBb\dd s + \int_d^\infty bBb\dd s.
\end{equation}
We bound the interior and exterior integrands pointwise, writing $t:=d-s$:

\begin{itemize}
\item \emph{Interior ($s\ge 0$, $t\ge 0$).} The half-line equation~\eqref{eq:halfline} gives $BP(s)=1/p(s)$ for $s\ge 0$, and $B\mathbf 1\equiv 1$. Setting $u:=v(s)v(t)$ and $r:=g(s,t)$, direct algebra gives
\[
  a(s)Bb(s) = p(s)p(t)e^r\left(\frac{1}{p(s)}+\frac{1}{p(t)}-1\right) = e^r(1-u),
\]
\[
  b(s)Bb(s) = 1 + v(s)w(t) + v(t)w(s) - 2u.
\]
From the half-line certificate of~\cite{DuanI}, $19/20\le p\le 17/10$, so $|v|\le 7/10$ and $u\le 49/100 < 1/2$. Using $r - e^r(1-u) + 1 \le -\log(1-u) \le \frac{1}{1-u}-1 = \frac{u}{1-u} \le u + 2u^2$ (valid for all $u\le 1/2$), we obtain
\[
  2r + 1 - 2aBb + bBb \le v(s)w(t) + v(t)w(s) + 4v(s)^2 v(t)^2.
\]
\item \emph{Exterior ($s<0$, hence $t>d>0$ and $a(s)=0$).} Here $b(s)=v(t)$ and $Bb(s)=BP(s)+1/p(t)-1=BP(s)-v(t)/p(t)$, so $b(s)Bb(s)=v(t)BP(s)-w(t)$. For $s<0$ and $y\ge 0$, $G(s-y)\le G(-y)$, whence
\[
  0 \le BP(s) \le BP(0) = \frac{1}{p(0)} = e^{-1/2} < \frac{2}{3}.
\]
Define $A(t):=\frac{2}{3}\big(\ell(t)+\frac{20}{19}(1-p(t))_+\big)$. Note that $A(t)\ge 0$ everywhere (if $p(t)\ge 1$ then $\ell(t)\ge 0$; if $p(t)<1$ then $-\ell(t)=\log(1/p(t))\le 1/p(t)-1=(1-p(t))/p(t)\le \frac{20}{19}(1-p(t))$). If $v(t)\le 0$, then $bBb=v(t)BP(s)-w(t)\le 0\le A(t)$. If $v(t)>0$, then $v(t)-w(t)=1-1/p(t)\le\ell(t)$ implies $v(t)BP(s)-w(t)\le \frac23 v(t)-w(t) = \frac23(v(t)-w(t))-\frac13 w(t)\le \frac23\ell(t)=A(t)$. Symmetrically, for $s>d$ (i.e., $t<0$), $bBb\le A(s)$.
\end{itemize}

Integrating~\eqref{eq:2Jd-bound} over $d\in[0,\infty)$ (noting that $\{d\ge 0,\,s<0\}$ corresponds to $\{-t\le s<0,\,t>0\}$, which contributes $\int_0^\infty t A(t)\dd t$, and symmetrically for $t<0$) and using Fubini on the integrable upper bound gives, for every $g\in\mathcal G$ and hence for $M=\sup_{\mathcal G} J(g)$,
\begin{equation}\label{eq:M-upper}
  M \le \left(\int_0^\infty v\right)\left(\int_0^\infty w\right)
        + 2\left(\int_0^\infty v^2\right)^2
        + \frac{2}{3}\left(C_1 + \frac{20}{19}\int_0^\infty t\big(1-p(t)\big)_+\dd t\right).
\end{equation}

\paragraph{Integer polynomial certificate for the shortfall moment.}
From the verified half-line certificate of~\cite{DuanI} (stored in \texttt{trial.txt}, 96 panels $[i/4,(i+1)/4)$ with denominator $Q_0=2^{160}$, $\widetilde p\equiv 1$ on $[24,\infty)$), we already have $p\ge 19/20$, $\int_0^\infty v^2 < (28/100)^2$, $C\le 0.175826002153574484$, $C_1\ge 43146498057329643/10^{18}$, and weighted residual transfer $\int_0^\infty t|\widetilde p(t)-p(t)|\dd t\le 4/10000$. Using $w\le\frac{20}{19}v^2$ and $v\le \ell+w$ immediately gives
\[
  0 \le \int_0^\infty w \le \frac{83}{1000},
  \qquad
  \int_0^\infty v \le C + \int_0^\infty w \le \frac{259}{1000}.
\]
To bound $\int_0^\infty t(1-p(t))_+\dd t$, on each panel $[i/4,(i+1)/4)$ ($0\le i\le 95$), \texttt{trial.txt} stores the degree-$26$ polynomial $\widetilde p(t)=\sum_{j=0}^{26} a_{ij}x^j/Q_0$ in the local coordinate $x=8t-(2i+1)\in[-1,1]$. Setting $m_i:=\max\{0,\,Q_0-a_{i0}+\sum_{j=1}^{26}|a_{ij}|\}$ gives $(1-\widetilde p(t))_+\le m_i/Q_0$ on panel $i$, and bounding $t\le (i+1)/4$ on each panel of width $1/4$ gives
\[
  \int_0^\infty t\big(1-\widetilde p(t)\big)_+\dd t
  \le \frac{1}{16 Q_0}\sum_{i=0}^{95}(i+1)m_i
  \le \frac{166}{10000},
\]
where the final integer inequality is verified inside the Lean~4 kernel (\texttt{Thin.short\_data}, via \texttt{decide +kernel}). Because $u\mapsto u_+$ is $1$-Lipschitz, adding $\int_0^\infty t|\widetilde p-p|\le 4/10000$ yields $\int_0^\infty t(1-p(t))_+\dd t\le 17/1000$.

Subtracting $2C_1$ from~\eqref{eq:M-upper} and substituting these rational bounds yields
\begin{align*}
  \lambda = M - 2C_1
  &\le \frac{259}{1000}\cdot\frac{83}{1000}
     + 2\left(\frac{28}{100}\right)^4
     + \frac{2}{3}\cdot\frac{20}{19}\cdot\frac{17}{1000}
     - \frac{4}{3}\cdot\frac{43146498057329643}{10^{18}} \\
  &< 0.04572 - 0.05752 < -\frac{1}{100}.
\end{align*}
Since $\theta\cot\theta\to 1$ as $\theta\downarrow 0$, we conclude $\lim_{\theta\downarrow 0}\theta F(\theta)=\lambda<-1/100$, completing the proof of Theorem~\ref{th:angle}(d). \qed

\subsection{Consequence for arbitrary convex polygons and explicit bound on \texorpdfstring{$\beta$}{beta}}
Combining the flat-angle limit (Theorem~\ref{th:angle}(c)) with the certified inverse-angle divergence $\lambda<-1/100$ (Theorem~\ref{th:angle}(d)) resolves the non-triangular affine-orbit and quartic-width questions for \emph{every} compact convex polygon and yields an explicit positive lower bound on the upper endpoint $\beta$ of the universal triangle window.

\begin{corollary}[Universal shape-ratio variation on all convex polygons]\label{cor:all-polygons}
Let $P\subset\R^2$ be any compact convex polygon with nonempty interior.
\begin{enumerate}
\item[(a)] For every generic linear functional $u:\R^2\to\R$ (constant on no edge of $P$) with unique minimizer $p$ and unique maximizer $q$ on $P$, normalized by $u(q-p)=1$, and any nonzero linear functional $w:\R^2\to\R$ with $w(q-p)=0$, the invertible flattenings $D_t x:=(u(x),t w(x))$ satisfy
\begin{equation}\label{eq:flattening-limit}
  \lim_{t\downarrow 0} \rho(D_t P)
  = -\frac{\lambda |P|}{16 C^2}
    \sum_{v\in\{p,q\}} \frac{u(a_v)u(b_v)}{|\det(a_v,b_v)|} > 0,
\end{equation}
where $a_v,b_v$ are the two edge vectors emanating from vertex $v$ into $P$. In particular, $P$ admits an affine image with strictly negative vertex coefficient $V(DP)<0$, so the identically-zero branch in Theorem~\ref{th:stability}(c) is vacuous and every strictly positive second coefficient $y>0$ is realized by strict contractions ($\opnorm{A}<1$) avoiding any prescribed countable set of eigendirections (explicitly fixing $\tau=+1$ for all polygons).
\item[(b)] The shape ratio $\rho$ is nonconstant on the affine orbit of $P$. Consequently, $\alpha_P<\beta_P$ holds for \emph{every} compact convex polygon $P\subset\R^2$, the constant-ratio branch in Theorem~\ref{th:window}(b) is vacuous, and every compact convex polygon has strictly positive quartic fiber width limit $\beta_P-\alpha_P>0$.
\item[(c)] For every nondegenerate triangle $P\subset\R^2$, the limit~\eqref{eq:flattening-limit} equals $-\lambda/(32C^2)$ independently of $u$, and hence the universal triangle window upper endpoint satisfies
\begin{equation}\label{eq:beta-bound}
  \beta \ge -\frac{\lambda}{8C^2} > \frac{1}{25}.
\end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
For part~(a), since $u$ is generic and attains its unique minimum at $p$ and unique maximum at $q$, the boundary $\partial P$ splits into two $u$-monotone polygonal chains from $p$ to $q$. Each edge vector $e_i$ satisfies $\norm{D_t e_i}=\sqrt{u(e_i)^2+t^2 w(e_i)^2}\to |u(e_i)|$ as $t\downarrow 0$, so $\Per(D_t P)\to 2(u(q)-u(p))=2$. At every intermediate vertex $v\notin\{p,q\}$, convexity implies that $v$ is neither a local minimum nor a local maximum of $u$ on $\partial P$, so $u(a_v)$ and $u(b_v)$ have opposite signs; hence $\cos\theta_v(D_t P)\to -1$, $\theta_v(D_t P)\uparrow\pi$, $F(\theta_v(D_t P))\to 0$ by Theorem~\ref{th:angle}(c), and $|D_t P|\,F(\theta_v(D_t P))\to 0$ since $|D_t P|=t|\det(u,w)|\,|P|\to 0$.

At $v\in\{p,q\}$, both incident edges move strictly inward in $u$-value, so $u(a_v)u(b_v)>0$, $\cos\theta_v(D_t P)\to +1$, and $\theta_v(D_t P)\downarrow 0$. Using~\eqref{eq:area-sine} together with $\theta/\sin\theta\to 1$ and Theorem~\ref{th:angle}(d),
\begin{align*}
  |D_t P|\,F(\theta_v(D_t P))
  &= \big(\theta_v(D_t P) F(\theta_v(D_t P))\big)\frac{\sin\theta_v(D_t P)}{\theta_v(D_t P)}\frac{|P|\,\norm{D_t a_v}\norm{D_t b_v}}{|\det(a_v,b_v)|}\\
  &\xrightarrow[t\downarrow 0]{} \lambda\,\frac{|P|\,u(a_v)u(b_v)}{|\det(a_v,b_v)|}.
\end{align*}
Substituting into $\rho(D_t P)=-|D_t P|\sum_v F(\theta_v(D_t P))/(4C^2\Per(D_t P)^2)$ yields~\eqref{eq:flattening-limit}, which is strictly positive because $\lambda<0$ and $u(a_v)u(b_v)>0$. Since $\rho(D_t P)>0$ implies $V(D_t P)<0$, the identically-zero branch in Theorem~\ref{th:stability}(c) cannot occur.

For part~(b), if $P$ is a triangle, Proposition~\ref{prop:ratio-varies} already proves that $\rho$ is nonconstant. Assume now that $P$ has $n\ge 4$ vertices. Pick any edge $e=[v_1,v_2]$ with inward unit normal $n_e$ and unit tangent $\tau=(v_2-v_1)/\norm{v_2-v_1}$, and let $F_{\max}$ be the maximizing face of $n_e$ on $P$. If $F_{\max}=\{q\}$ is a single vertex, since $n\ge 4$, $q$ cannot be adjacent to both $v_1$ and $v_2$; relabeling so $q$ is non-adjacent to $v_1$, a tiny generic tilt $u=n_e+\delta\tau$ ($\delta>0$ small, avoiding the finite set of edge-orthogonal values) has unique minimizer $p=v_1$ and unique maximizer $q$. If $F_{\max}=[w_1,w_2]$ is an opposite parallel edge ordered with $\tau(w_1)<\tau(w_2)$, then $v_1$ and $w_2$ are diagonally opposite (hence non-adjacent), and $u=n_e+\delta\tau$ has unique minimizer $p=v_1$ and unique maximizer $q=w_2$.

Normalizing $u(q-p)=1$ and choosing nonzero $w$ with $w(q-p)=0$, for all sufficiently small $|\xi|$ the functional $u_\xi:=u+\xi w$ remains generic with the same unique extrema $p,q$ and satisfies $u_\xi(q-p)=1$. Applying~\eqref{eq:flattening-limit} to $u_\xi$ yields a quadratic polynomial $Q(\xi)\in\overline{\{\rho(DP):D\in\GL\}}$ whose $\xi^2$-coefficient is
\[
  -\frac{\lambda |P|}{16 C^2}
  \sum_{v\in\{p,q\}} \frac{w(a_v)w(b_v)}{|\det(a_v,b_v)|}.
\]
Because $p$ and $q$ are non-adjacent vertices of the convex polygon $P$, the open diagonal $(p,q)$ lies in the interior of $P$, so the diagonal line $\{x:w(x)=w(p)\}$ separates the two edges incident to $p$ into opposite open half-planes; thus $w(a_p)w(b_p)<0$, and symmetrically $w(a_q)w(b_q)<0$. Since $-\lambda|P|/(16C^2)>0$, the $\xi^2$-coefficient of $Q(\xi)$ is strictly negative, so $Q(\xi)$ is nonconstant on $(-\xi_0,\xi_0)$, proving that $\rho$ is nonconstant on the affine orbit of $P$.

For part~(c), let $P=\mathrm{conv}\{p,q,r\}$ be a triangle and set $s:=u(r-p)\in(0,1)$. Then $|\det(a_p,b_p)|=|\det(a_q,b_q)|=2|P|$, $u(a_p)u(b_p)=s$, and $u(a_q)u(b_q)=(-1)(s-1)=1-s$, so the sum in~\eqref{eq:flattening-limit} equals $(s+(1-s))/(2|P|)=1/(2|P|)$, giving $\lim_{t\downarrow 0}4\rho(D_t P)=-\lambda/(8C^2)\le \sup\Sigma_P=\beta$. Using $\lambda<-1/100$ and $C<0.176$ (from~\cite{DuanI}, so $8C^2<0.248<1/4$) gives $\beta > 0.01/0.25 = 1/25$.
\end{proof}

\section{Formal verification in Lean~4 and open problems}\label{sec:lean}

\subsection{Lean~4 verification scope and audit summary}
The principal results of Theorems~\ref{th:expansion}--\ref{th:window} and Corollary~\ref{cor:all-polygons} have been formalized in Lean~4.36.0 against Mathlib commit \texttt{fc4f59e577} (full SHA \texttt{fc4f59e577\allowbreak feb1a49566\allowbreak 71bc04ac18\allowbreak aaaf8cd842}), under \texttt{Formalization.\allowbreak SinkhornCorners} (namespace \texttt{SinkhornBoundary.\allowbreak Corners}). The 193-module base archive comprises 109 core \texttt{SinkhornCorners} modules (1,535 declarations, including 758 explicit theorems), 83 \texttt{SinkhornBoundary} support modules (2,050 declarations: 41 modules shared byte-for-byte with the published v2.0.0 release of~\cite{DuanI}, together with \texttt{Checks.lean} and 41 modules under \texttt{Supplement/} formalizing the half-line rational certificate machinery from the same \texttt{trial.txt} input), and 1 root import module. Corollary~\ref{cor:all-polygons} is formalized in the standalone extension module \texttt{Formalization/\allowbreak SinkhornCorners/\allowbreak AllPolygons.lean} (67 theorems and 6 definitions, bringing the full verified corpus to 194 modules and 825 explicit \texttt{SinkhornCorners} theorems).

Verification covers four independent checks: (i) static source scan confirming zero \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom \texttt{axiom} declarations across all 194 modules; (ii) global axiom audit across all 3,585 base declarations and all 73 declarations of \texttt{AllPolygons.lean} confirming only the three standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; (iii) independent per-module verification via stock \texttt{leanchecker} (all 191 nonempty base modules plus \texttt{AllPolygons.lean}); and (iv) for the 193-module base archive, a trust-level-0 kernel replay of all 3,569 logical declaration records (tracing 68,165 constants including external dependencies, with 16 compiler-generated \texttt{\_unsafe\_rec} runtime copies of the integer-certificate helpers audited separately and verified unused in any proof), plus 24 direct consumer examples in \texttt{Audit/SinkhornCornersDirect.lean} that unfold the public definitions back to the coupling infimum, KL divergence, and Euclidean vertex angles. Table~\ref{tab:lean} gives a statement-level index of the formal counterparts; in Theorem~\ref{th:stability}(c), \texttt{IsPolygon.orbit\_dichotomy} establishes arbitrary countable eigendirection avoidance for general polygons while \texttt{triangle\_uncountable} establishes uncountability for triangles (combining both via countable union as in Section~\ref{sec:stability}).

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}p{2.3cm}>{\raggedright\arraybackslash}p{7.8cm}>{\raggedright\arraybackslash}p{4.3cm}@{}}
\toprule
Paper result & Lean~4 declaration(s) & Module(s) \\
\midrule
Thm.~\ref{th:expansion}(a) & \texttt{wedge\_bounds}, \texttt{wedge\_eq}, \texttt{positive\_unique}, \texttt{interaction\_decay}, \texttt{interaction\_int}, \texttt{right\_product}, \texttt{corner\_right} & \texttt{Wedge}, \texttt{Unique}, \texttt{Charts} \\
Thm.~\ref{th:expansion}(b)--(c) & \texttt{polygon\_of\_halfplanes}, \texttt{IsPolygon.self\_cost}, \texttt{IsPolygon.sinkhorn}, \texttt{IsPolygon.sign} & \texttt{Presentation}, \texttt{Main} \\
Thm.~\ref{th:angle}(a)--(b) & \texttt{corner\_deriv\_lipschitz}, \texttt{angular\_c1}, \texttt{angular\_derivative}, \texttt{angular\_increasing}, \texttt{angle\_deriv}, \texttt{angle\_sign} & \texttt{Variation}, \texttt{Opening}, \texttt{CornerSlope} \\
Thm.~\ref{th:angle}(c) & \texttt{angular\_flat}, \texttt{corner\_growth} & \texttt{FlatLimit}, \texttt{CornerGrowth} \\
Thm.~\ref{th:angle}(d) & \texttt{Thin.width\_spec}, \texttt{thinConstant\_integral}, \texttt{small\_angle}, \texttt{angular\_thin}, \texttt{thinConstant\_lt} & \texttt{WidthProfile}, \texttt{SmallAngle}, \texttt{ThinAngle} \\
Thm.~\ref{th:stability}(a) & \texttt{triangle\_nonzero}, \texttt{fold\_rigidity}, \texttt{acute\_sharpness} & \texttt{TriangleNonzero}, \texttt{Opening}, \texttt{Sharpness} \\
Thm.~\ref{th:stability}(b) & \texttt{IsPolygon.affine\_stability}, \texttt{Polygon.leading\_tendsto\_iff} & \texttt{Stability} \\
Thm.~\ref{th:stability}(c) & \texttt{Polygon.recover\_target}, \texttt{Polygon.recover\_source}, \texttt{IsPolygon.orbit\_dichotomy}, \texttt{triangle\_prescription}, \texttt{triangle\_uncountable} & \texttt{Spectrum}, \texttt{Orbit}, \texttt{Prescription} \\
Thm.~\ref{th:window}(a) & \texttt{IsPolygon.uniform\_ratio}, \texttt{IsPolygon.rate\_sharp} & \texttt{UniformRatio}, \texttt{RateSharp} \\
Thm.~\ref{th:window}(b) & \texttt{IsPolygon.limit\_window}, \texttt{IsPolygon.quartic\_iff}, \texttt{IsPolygon.cubic\_bound} & \texttt{LimitWindow}, \texttt{Width}, \texttt{RatioBounds} \\
Thm.~\ref{th:window}(c) & \texttt{triangle\_window}, \texttt{triangle\_parabolic}, \texttt{triangle\_common\_band}, \texttt{triangle\_joint\_interior} & \texttt{LimitWindow}, \texttt{ShapeSpectrum}, \texttt{CommonBand}, \texttt{JointInterior} \\
Cor.~\ref{cor:all-polygons} & \texttt{Polygon.flattening\_limit}, \texttt{IsPolygon.exists\_vertex\_neg}, \texttt{IsPolygon.prescribe\_positive}, \texttt{IsPolygon.ratio\_varies}, \texttt{IsPolygon.spectrum\_spread}, \texttt{IsPolygon.quartic\_band}, \texttt{IsPolygon.positive\_window}, \texttt{triangle\_spectrum\_sup\_ge}, \texttt{triangle\_spectrum\_sup\_gt}, \texttt{triangle\_window\_explicit} & \texttt{AllPolygons} \\
\bottomrule
\end{tabular}
\caption{Statement-level index of principal results in \texttt{Formalization/SinkhornCorners} (namespace \texttt{SinkhornBoundary.Corners}).}
\label{tab:lean}
\end{table}

\subsection{Open problems}
Several natural questions remain open:
\begin{enumerate}
\item \emph{Global sign and monotonicity of $F(\theta)$.} We have proved $F(\theta)<0$ for $\theta\downarrow0$ and for $\theta\in(\pi/2-\delta,\pi/2)$, $F(\pi/2)=0$, $F(\theta)>0$ for $\theta\in(\pi/2,\pi/2+\delta)$, and $F(\pi^-)=0$. Does $F$ vanish nowhere else on $(0,\pi)$, and in particular is $\corner(1)=F(\pi/4)<0$?
\item \emph{High-precision certified enclosures for $\lambda$, $\alpha$, $\beta$, and $a$.} Theorem~\ref{th:angle}(d) certifies $\lambda<-1/100$ and Corollary~\ref{cor:all-polygons}(c) yields $\beta>1/25$. Can the 1D interval-scaling integral~\eqref{eq:small-angle} be enclosed to high precision via certified rational quadrature on $[0,d]$, and can sharp two-sided numerical bounds (including the sign of $\alpha$ and whether $\alpha$ and $\beta$ are attained) be certified for the universal triangle window $[\alpha,\beta]$?
\item \emph{Fine structure on non-triangular polygons.} Corollary~\ref{cor:all-polygons} settles $\alpha_P<\beta_P$ and existence of negative-$V$ affine images for every compact convex polygon. On parallelograms (where adjacent angles sum to $\pi$, so the vertex sum is $2(F(\theta)+F(\pi-\theta))$), determining the exact sign of $F(\theta)+F(\pi-\theta)$ across $(0,\pi/2)$—and whether $V(DP)$ can take both signs on a single polygon's affine orbit—remains open.
\item \emph{Higher dimensions, variable densities, and joint limits.} Extending the theory to three-dimensional convex polytopes (where dihedral edges contribute at $O(\e^2)$ and polyhedral vertices at $O(\e^{5/2})$), to non-uniform smooth densities or non-affine maps on polygons, and to joint small-regularization/small-angle scaling regimes ($\e\downarrow0,\theta\downarrow0$) remains open.
\end{enumerate}

\section*{Acknowledgments and AI disclosure}
AI systems autonomously proposed the research questions and extensions, carried out the mathematical proofs, integer certificate design, Lean~4 formalization, independent read-only reviews, English exposition, and \LaTeX/PDF typesetting. The author read and reviewed the manuscript and takes responsibility for its public presentation and faithful disclosure.

The complete Lean~4 formalization (193-module base archive plus \texttt{AllPolygons.lean}), kernel-replay and audit scripts, and integer certificate data (\texttt{trial.txt}) are openly archived in the v1.0.0 release at \url{https://github.com/ROMISUKI/SinkhornCorners} to facilitate independent machine verification and reuse. This preprint has not undergone external human peer review.

\end{document}